\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=25mm,headheight=14pt,headsep=6mm,footskip=12mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{array,booktabs,tabularx}
\usepackage{microtype}
\usepackage[hidelinks,unicode]{hyperref}

\hypersetup{
  pdftitle={Low-Energy Asymptotic Completeness and Positive Effective Mass for the Ultraviolet-Renormalized Translation-Invariant Massless Nelson Model at Arbitrary Coupling},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Mathematical physics and scattering theory},
  bookmarksnumbered=true,
  bookmarksopen=true,
  bookmarksopenlevel=1
}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\theoremstyle{definition}
\newtheorem*{theorem}{Theorem}
\title{Low-Energy Asymptotic Completeness and Positive Effective Mass for the Ultraviolet-Renormalized \texorpdfstring{T\kern0.04em r}{Tr}anslation-Invariant Massless Nelson Model at Arbitrary Coupling}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{January 1, 2027}

\begin{document}
\begingroup
\renewcommand{\LARGE}{\fontsize{19}{23}\selectfont\bfseries}
\maketitle
\endgroup
\markright{\normalfont\small Qian Peng and Peiwei Wu\hfill
  \itshape The massless Nelson model at arbitrary coupling\hfill}

\begin{abstract}
For a spinless particle coupled to a massless scalar field in three dimensions,
we prove low-energy asymptotic completeness at every finite real coupling \(\lambda\).
We work with the ultraviolet-renormalized translation-invariant Nelson Hamiltonian
at zero infrared cutoff. The incoming and outgoing wave operators map the comparison
states of energy below \(E_*+d(\lambda)\) unitarily onto the corresponding physical
spectral subspace. The width \(d(\lambda)>0\) may shrink with the coupling.
The dispersion is \(C^2\) near the low-energy momentum set and satisfies
\(E''(0)=m_{\mathrm{eff}}^{-1}\mathbf 1\ge 2R_*^{-2}\mathbf 1>0\).
We isolate the ground projection at a positive lower frequency and obtain summable
bounds on the change in curvature as that frequency decreases. A coherent subtraction
identifies the energy left after measuring the radiation. A comparison uniform in
the preparation time then proves surjectivity without a finite mean boson number
assumption. At nonzero coupling the band Weyls act in a velocity-dependent non-Fock
representation. After correction the tail projection is the identity and the
residual vacuum has multiplicity one. At zero coupling the channel is free.
\end{abstract}

\section{Result and construction}\label{sec:1}

After the radiation from a moving particle has been measured, what energy remains
at the residual momentum \(q\)? In the massless Nelson model the expected answer
is the bottom \(E(q)\) of the momentum fiber. At nonzero coupling the mean
number of bosons in the coherent profile diverges logarithmically even
at rest, and different velocities give disjoint representations.
Thus we must determine the velocity from the interacting dispersion and identify
the representation in which the remaining particle is a vacuum for the corrected
fields. The energy identity alone would allow several copies of that vacuum.

\paragraph{Dispersion and scattering.}
The ultraviolet subtraction goes back to Nelson~\cite{Nelson}.
Fr{\"o}hlich~\cite{Frohlich} studied the infrared problem for scalar particles
and the disjointness of radiation representations from the Fock representation.
At small coupling Bachmann, Deckert and Pizzo~\cite{BDP} constructed a mass shell
for the transformed Hamiltonian with both cutoffs removed. With a smooth
ultraviolet cutoff, Dybalski and Pizzo~\cite{DP} proved \(C^2\) regularity and
strict convexity of the limiting dispersion at small momenta and small coupling,
including the infrared-singular case. The curvature matters for scattering.
In the model with an ultraviolet cutoff, Pizzo's construction of infraparticle
states and asymptotic Weyls~\cite{Pizzo} assumes a positive lower curvature
bound uniform in the infrared cutoff.
Beaud, Dybalski and Graf~\cite{BDG} obtained a norm limit for infraparticle
states at small coupling with an ultraviolet form factor.

A further question is whether the scattering states exhaust a spectral subspace.
Fr{\"o}hlich, Griesemer and Schlein~\cite{FGS} proved Compton completeness
at small coupling, with an ultraviolet cutoff and a fixed positive
infrared cutoff, below an energy where the free particle speed is bounded
strictly below \(1/3\). For a massive field, Dybalski and
M{\o}ller~\cite{DM} proved two-body completeness below the two-boson threshold
at arbitrary coupling, in particular for the Nelson model with an ultraviolet
cutoff. Here arbitrarily many bosons can share an arbitrarily small energy.
We prove the range equality~\eqref{eq:3} on an open interval above the minimum.

\paragraph{Comparison at fixed charge.}
In the spinless Pauli--Fierz model, Wen~\cite{Wen} used radial occupation
estimates and ordered rotations at fixed total momentum to treat low-energy
Compton scattering at weak coupling with a sharp ultraviolet cutoff and
no infrared cutoff. We adapt the
Gaussian phase argument, compactness method and treatment of recoil from our
arbitrary-coupling analysis of that spinless model~\cite{WP-PF}. We follow
the order of the frequency intervals in our analysis of the massless Nelson
model at weak coupling with a fixed smooth ultraviolet cutoff~\cite{WP-Nelson}. We give the
spectral and dynamical arguments for the renormalized scalar model below.

We retain from our weak-coupling argument the late separation of the radiation,
the comparison on successive frequency intervals and the identification of
the corrected tail and vacuum multiplicity. Three estimates allow us to fix
\(\lambda\) arbitrarily. In Section~\ref{sec:2} we move the Gross splitting
point while keeping the subtraction fixed. In Section~\ref{sec:3} compactness
after two displacements isolates the initial ground projection. At each scale
\(b\) we then prove a real gap with the full recoil before estimating the
change in the Hessian by \(O(b^{1/6})\). In Section~\ref{sec:5} a displaced
annihilation map gives a norm error \(O(d^{1/8}\sqrt b)\). In the energy
estimate this replaces a loss \(C\lambda^2 b\) by \(o_d(1)b\) for \(b\le C'd\).
The window can therefore be chosen before the range argument begins.
Appendix~\ref{sec:obstructions} explains the order of these choices.

\subsection{Guide to the proof}

\begin{center}
\small
\renewcommand{\arraystretch}{1.15}
\setlength{\tabcolsep}{5pt}
\begin{tabularx}{\linewidth}{@{}lYY@{}}
\toprule
\textbf{Step} & \textbf{Conclusion} & \textbf{Where it enters} \\
\midrule
\eqref{eq:4}--\eqref{eq:9} & Uniform form estimates, dispersion bounds and soft moments & All subsequent estimates \\
\addlinespace[2pt]
\eqref{eq:10a}--\eqref{eq:10k} & Compactness at rest, gap and moving derivatives & Coherent comparison \eqref{eq:11}--\eqref{eq:12} \\
\addlinespace[2pt]
\eqref{eq:13}--\eqref{eq:25} & Local outgoing Fock factors and radial propagation & The displaced estimate \eqref{eq:25a} and the late separation \\
\addlinespace[2pt]
\eqref{eq:25a}--\eqref{eq:27} & All remaining energy equals the residual dispersion & Ground projection in~\eqref{eq:30} \\
\addlinespace[2pt]
\eqref{eq:28}--\eqref{eq:33} & Preparation at arbitrarily late times & Uniform input estimates for \eqref{eq:56} \\
\addlinespace[2pt]
\eqref{eq:34}--\eqref{eq:56} & Construction of a strong limit with prescribed initial norm & Range and field intertwinings \\
\addlinespace[2pt]
\eqref{eq:57}--\eqref{eq:62} & Surjectivity, removal of auxiliary modes, corrected tail and vacuum & Theorem \\
\bottomrule
\end{tabularx}
\end{center}

\subsection{Hamiltonian and comparison space}

We set the particle mass and wave speed equal to one. We use Lebesgue measure \(d^3k\), \(r=|k|,\ n=k/r\), and a real coupling \(\lambda\). The scalar product is linear on the right. Put
\[
 \begin{gathered}
 g(k)=\lambda/\sqrt{2r},\quad \phi(h)=a^*(h)+a(h),\\
 D(h)=\exp(a^*(h)-a(h)),\quad W(h)=D(ih).
 \end{gathered}
\]
Let \(\mathcal F\) be the symmetric Fock space over \(L^2(\mathbb R^3)\), with \(H_f=d\Gamma(r)\) and
\(P_f=d\Gamma(k)\). At ultraviolet (UV) cutoff \(\Lambda\ge2\) the Hamiltonian in total momentum
coordinates is
\[
 H_\Lambda(P)=\tfrac12(P-P_f)^2+H_f+\phi(1_{r\le\Lambda}g)
    +\int_{2<r\le\Lambda}\frac{g^2}{r+r^2/2}\,d^3k .
 \tag{1}\label{eq:1}
\]
Thus the renormalization convention subtracts the negative self-energy above 2. Including the finite
part below 2 only translates every energy by the same constant. The infrared (IR) cutoff is
\(\sigma=0\) throughout. Denote the limit by \(H_{\mathrm{ren}}\), its fiber bottom by \(E(P)\), and
set
\[
 \begin{gathered}
  E_*=\inf E,\qquad d=d(\lambda)>0,\qquad D_*=E_*+d,\\
  \mathcal O=\{q:E(q)<D_*\},\qquad \mathcal L=1_{H_{\mathrm{ren}}<D_*}\mathcal H .
 \end{gathered}
\]
Here \(\mathcal H=\int^\oplus \mathcal F\,dP\). The laboratory space with particle momentum \(p\)
is identified with this space by \(P=p+\sum_\ell k_\ell\) in each sector. Thus
\(W_{\mathrm{lab}}(h)\) is the image of \(1\otimes W(h)\), and a laboratory creation increases
total \(P\) by the created momentum. The field in~\eqref{eq:1} acts at fixed \(P\). Write
\(T(u,y)=\exp(iuH_{\mathrm{ren}}-iy\cdot P)\).

Fix a real smooth radial \(\zeta\) equal to one below \(1/4\) and zero for \(r\ge1/2\). This function
fixes the comparison profile and leaves the Hamiltonian unchanged. Define
\[
 \mathcal C=L^2(\mathcal O,d^3q;\mathcal F),\qquad
 f(q,k)=\frac{\zeta(r)g(k)}{r-k\cdot\nabla E(q)},\qquad
 R_{u,y}(k)=e^{iur-iy\cdot k}.
\]
In these coordinates set
\[
 \begin{aligned}
 \pi_f(h)&=e^{2i\operatorname{Re}\langle h,f(q)\rangle} W(h),\\
 U(u,y)&=e^{iuE(q)-iy\cdot q}
  \lim_{\delta\downarrow0}D(f_\delta)^*\Gamma(R_{u,y})D(f_\delta),
 \quad f_\delta=1_{r>\delta}f .
 \end{aligned}
 \tag{2}\label{eq:2}
\]
We use the test space
\[
 \mathfrak h_{\rm band}=
 \bigcup_{0<\epsilon<R<\infty}L^2(\{k:\epsilon<|k|<R\},d^3k)
\]
with extension by zero. Its elements, called band tests, are the arguments of
\(\pi_f\) in~\eqref{eq:2} and of the active asymptotic fields.
We shall have \(E\in C^2\) near \(\mathcal O\),
\(|\nabla E|<1/4\). The limit exists strongly, locally uniformly. The Weyl formula gives the phase
\(\exp(i\,\operatorname{Im}\langle f_\delta,R_{u,y}f_\delta\rangle)\) and displacement
\((R_{u,y}-1)f_\delta\) before \(\Gamma(R_{u,y})\). Both converge since \(\int r|f|^2<\infty\)
uniformly. The radiation energy is the sum of the nonnegative conjugated band energies, with momentum
dominated in magnitude by that energy. Indeed on disjoint bands the conjugated translations
act on separate Fock factors. Their nonnegative energy sums have finite limit a.e. in joint
spectral calculus since their expectations on a dense set of finite-band finite-particle packets
of bounded energy are bounded by the field bound and \(\int r|f|^2\). The projection where
the sum diverges therefore vanishes. The exponentials converge by spectral calculus and agree
with \eqref{eq:2}, which also gives the group law by strong convergence of the unitaries and their adjoints.
On \(0<\delta<b<1/4\),
\[
 \|1_{\delta<r<b}f(q)\|^2
 =\frac{2\pi\lambda^2}{1-|\nabla E(q)|^2}\log(b/\delta).
\]
Consequently the representation in each fiber is non-Fock for \(\lambda\ne0\). Indeed band tests
proportional to the truncated profile divided by its squared norm tend to zero in \(L^2\) while
retaining a nontrivial Weyl phase. For \(\lambda\ne0\) different velocities also give disjoint irreducible representations.
The squared norm of the difference of the truncated profiles on \((\delta,b)\) is
\[
 \frac{\lambda^2}2\log(b/\delta)\int_{S^2}
 \frac{|n\cdot(v-w)|^2}{(1-n\cdot v)^2(1-n\cdot w)^2}\,d\Omega .
\]
For \(\lambda\ne0\) and \(v\ne w\) the same small-test argument applied to the difference rules out unitary equivalence,
and the scalar phases leave the fiber Weyl commutant trivial.

The restriction on the tests is essential. For \(\lambda\ne0\) take
\(h=1_{0<r<e^{-2}}g/(r\log(1/r))\). Its squared norm is finite since
\(\int_0^{e^{-2}}dr/(r\log^2(1/r))<\infty\). On the other hand, for
\(v=\nabla E(q)\) and \(0<\delta<e^{-2}\),
\[
 \langle h,f_\delta(q)\rangle
 =\frac{\lambda^2}{2}\int_{S^2}\frac{d\Omega}{1-n\cdot v}
   \int_\delta^{e^{-2}}\frac{dr}{r\log(1/r)} .
\]
The angular integral is finite and positive. The real pairing increases
continuously to infinity, so even the truncated phase has no limit.

\subsection{Low-energy asymptotic completeness}

In the theorem, for each sign, \(h\) ranges over \(\mathfrak h_{\rm band}\)
in the strong limits, the closed spans defining \(\mathcal K_\pm\), and the
intertwining identities. The spans use all such \(h\) and all vectors of
\(\mathcal L\). Any finite family of tests lies in a common band, so products
of Weyls give the same spans.
\par\nopagebreak[4]
\begin{theorem}
For every finite \(\lambda\in\mathbb R\) there is a \(d(\lambda)>0\) such that the following
assertions hold for the renormalized Hamiltonian with \(\Lambda=\infty\) and \(\sigma=0\).
The dispersion \(E\) is \(C^2\) on a neighborhood of \(\mathcal O\), and its Hessian at rest
satisfies
\[
 E''(0)=m_{\mathrm{eff}}^{-1}\mathbf{1}\ge 2R_*^{-2}\mathbf{1}>0 ,
\]
where \(R_*\) is the radius in~\eqref{eq:8b} and \(m_{\mathrm{eff}}\) is the renormalized effective mass.
For either sign, let
\[
 \begin{aligned}
 \pi_\pm(h)&=\operatorname*{s-lim}_{t\to\pm\infty}
 e^{itH_{\mathrm{ren}}} W_{\mathrm{lab}}(e^{-itr}h)e^{-itH_{\mathrm{ren}}},\\
 \mathcal K_\pm&=\overline{\operatorname{span}}\{\pi_\pm(h)\mathcal L\}.
 \end{aligned}
\]
The limits exist on \(\mathcal L\) and extend as the same strong limits on \(\mathcal K_\pm\).
There are unitaries \(\Omega_\pm:\mathcal C\longrightarrow\mathcal K_\pm\) satisfying
\[
 T(u,y)\Omega_\pm=\Omega_\pm U(u,y),\qquad
 \pi_\pm(h)\Omega_\pm=\Omega_\pm\pi_f(h).
\]
The comparison and physical low-energy spaces obey
\[
 \Omega_\pm\,1_{H_U<D_*}\mathcal C=\mathcal L ,
 \tag{3}\label{eq:3}
\]
where \(H_U\) generates \(U(u,0)\) with the positive exponential convention. In particular
the restrictions in~\eqref{eq:3} are unitary onto the physical low-energy projection. This formulation
on the Weyl-generated spaces allows the fields to change energy. Subtracting the measured
band translations leaves \((E(q),q)\). After correcting the fields by \(f\), the simultaneous vacuum
has residual momentum of Lebesgue class and multiplicity one on \(\mathcal O\), and the whole corrected
tail projection is \(F=1\).
\end{theorem}

Section~\ref{sec:12} constructs the maps and specifies the tail limit. The theorem concerns the
open low-energy projection and requires no Fock ground vector at a specified total momentum.
Disintegration gives a statement for almost every total momentum. We make no claim of high-energy
completeness or of equivalence with every time-dependent prescription for infraparticle states.

\paragraph{Proof strategy.}
We prove the outgoing assertion first and use complex conjugation for the
incoming one. We use the spectral theorem, the form representation theorem, the elementary Fock and
Weyl calculus, and standard Fourier and smooth functional calculus. All constants may depend on the fixed coupling. We choose the window in Sections~\ref{sec:3} and~\ref{sec:5}.
Unless specified, the estimates there are uniform as its width decreases.

The two parts of the proof meet in~\eqref{eq:56}. First, at a late time, a low physical
vector can be separated into a hard ground vector and a radiation packet with uniform estimates on its
radial positions. The separation need only converge for a fixed finite set of frequency intervals.
Second, starting with any such packet, the comparison evolution has summable errors uniformly in the
time at which the packet was prepared. Putting these facts together shows that the distance of the
physical vector to the closed range is zero. The tail limit is deduced only after identifying the range
and its measured Weyls.

\section{Ultraviolet renormalization and the soft variables}\label{sec:2}

The Gross transformation~\cite{Gross}, in the form used for the Nelson
Hamiltonian~\cite{Nelson,BDP}, separates two choices of scale.
The lower endpoint of the subtraction in~\eqref{eq:1} fixes the energy origin.
The lower endpoint \(\kappa\ge2\) of the displacement can be chosen large
depending on \(\lambda\) to control the transformed form. Let \(D_r=r+r^2/2\) and write
\[
 \begin{gathered}
 R=P-P_f,\quad H_{\mathrm{free}}=R^2/2+H_f,\\
 B=-1_{r>\kappa}g/D_r,\quad B_\Lambda=1_{r\le\Lambda}B,\quad
 c_\kappa=4\pi\lambda^2\log((\kappa+2)/4).
 \end{gathered}
\]
For \(\Lambda\ge\kappa\), set \(A_l=a(k_l B_\Lambda)\). In Gross coordinates
\(D(B_\Lambda)^* H_\Lambda D(B_\Lambda)\) is the form
\[
 H_{\mathrm{free}}+c_\kappa+\phi(1_{r\le\kappa}g)
 -\sum_l(A_l^*R_l+R_l A_l)
 +\sum_l\left(A_l^*A_l+\tfrac12(A_l^{*2}+A_l^2)\right).
 \tag{4}\label{eq:4}
\]
Indeed \(\int k|B_\Lambda|^2=0\). In the kinetic square \(R_l\) becomes \(R_l-A_l-A_l^*\).
Normal ordering the cross terms gives \(\phi(r^2B_\Lambda/2)\), and the contraction contributes
\(\int r^2 |B_\Lambda|^2/2\). With the field energy and source this gives, on the transformed region,
\[
 g+D_rB=0,\qquad D_rB^2+2gB+g^2/D_r=0.
\]
The full \emph{positive} counterterm in~\eqref{eq:1} is exactly
\(4\pi\lambda^2\log((\Lambda+2)/4)\). The finite part from 2 to \(\kappa\) in~\eqref{eq:4} is essential to
independence of the splitting point.

The radial densities of \(\|B\|^2,\ \|kB/\sqrt r\|^2,\ \|kB\|^2\), respectively, are
\[
 8\pi\lambda^2\left(\frac1{r(r+2)^2},\ \frac1{(r+2)^2},\ \frac r{(r+2)^2}\right)
 \qquad (r>\kappa).
\]
In particular \(\|B\|^2\le4\pi\lambda^2/\kappa^2\).
For \(\lambda\ne0\) the first two densities are integrable at infinity and
the third has a logarithmically divergent integral. At zero coupling all three vanish.
Put \(t^2=8\pi\lambda^2/(\kappa+2)\), \(H_>=d\Gamma(r1_{r>\kappa})\). Then
\(\sum_l\|A_l z\|^2\le t^2\|H_>^{1/2}z\|^2\). No bound on \(A_l^*\) as an operator on this domain is used.

For two kernels supported above \(\kappa\) put
\[
 C(w,w')^2=\iint \frac{|w(k)w'(p)|^2}{r+|p|}\,d^3k\,d^3p.
\]
On the sector with \(m+2\) such bosons, Cauchy--Schwarz in the removed variables and symmetry give
\[
 \|a(w)a(w')z_{m+2}\|\le C(w,w')\sqrt{2(m+1)}\|H_>^{1/2}z_{m+2}\|.
\]
The factor is the square root of \((m+2)(m+1)\,2/(m+2)\). Sum against the testing sectors using
\(m\le H_>/\kappa\). If \(w_l=k_l B_\Lambda\), then
\[
 \sum_l C(w_l,w_l)\le 2^{-1/2}\int |kB|^2 r^{-1/2}d^3k
 \le 2^{-1/2}\,16\pi\lambda^2/\sqrt\kappa .
\]
For a unit vector the pair part of~\eqref{eq:4} thus costs at most
\[
 (16\pi\lambda^2/\sqrt\kappa)
 (\kappa^{-1/2}\langle H_>\rangle+\langle H_>\rangle^{1/2}).
\]
The cross and number terms together cost at most
\((\sqrt2 t+t^2)\langle H_{\mathrm{free}}\rangle\). For definiteness one can use
\(\kappa=2^{14}(1+\lambda^2)\), for which \(\sqrt2 t+t^2+16\pi\lambda^2/\kappa<1/4\).
The remaining square roots, including the expectation of the compact field, are absorbed by
\(H_{\mathrm{free}}/4+C_\lambda\). With \(C_\lambda\) allowed to change, this gives
\[
 \tfrac12 H_{\mathrm{free}}-C_\lambda\le H\le 2 H_{\mathrm{free}}+C_\lambda .
 \tag{5}\label{eq:5}
\]
All bounds are uniform in total momentum, upper cutoff \(\Lambda\ge\kappa\), and the restrictions
and extra free copies below. The vacuum trial has value \(|P|^2/2+c_\kappa\).

Any UV tail in an annihilator has vanishing weighted norm. In a pair, one tail suffices by
\((r+|p|)^{-1}\le(2\sqrt{r|p|})^{-1}\). Polarization gives convergence of the forms in norm relative
to \(1+H_{\mathrm{free}}\), on the common domain
\(\mathcal Q_P=D(P-P_f)\cap D(H_f^{1/2})\).
The limit is closed by~\eqref{eq:5}. Sandwiching the forms shifted by a sufficiently large constant with
\((1+H_{\mathrm{free}})^{-1/2}\) and inverting proves uniform norm resolvent convergence.
Hereafter \(A_l\) uses the limiting kernel. Returning to the physical representation gives
\(H_{\mathrm{ren}}=D(B)H D(B)^*\) before enlarging the field space. Indeed
\(\|(D(B_\Lambda)-D(B))(1+H_f)^{-1/2}\|\to0\) by integrating the generator on the input for the
difference displacement, using both its ordinary and \(1/\sqrt r\)-weighted norms. Together with
\eqref{eq:5} and adjunction this proves norm resolvent convergence in the original representation as well.
The physical form domain is \(D(B)\mathcal Q_P\). Local continuity in momentum follows by the form
differences below. The uniform estimates also apply to the direct integrals.

\subsection{Independent copies of frequency intervals}

Let \(s_i=2^{-i}\), \(I_i=(s_i/2,2s_i)\), \(i\ge0\), and \(I_c=(1,\infty)\). Choose real smooth radial
functions \(u_i,u_c\) with squares summing to one, supported inside their intervals with uniform scaled
margins and scaled derivative bounds. Take \(u_c=1\) by \(r=1.9\). One obtains these functions by
normalizing scaled positive bumps covering the half-line together with an upper step. The isometry
\(\mathcal I h=(u_c h,(u_i h)_i)\) has range reducing \(r,k\) in the direct sum of the interval spaces.
We call the first summand the core and the other summands soft colors.
The intervals overlap in frequency, but their copies in the direct sum are orthogonal.

In laboratory coordinates the enlarged physical system is exactly the original system tensored with
free Fock space over \(\mathfrak b=(\operatorname{Ran}\mathcal I)^\perp\), with additive energy and
momentum. This follows at finite cutoff and then in the limit. The Gross shift acts in \(c\) only. The
remaining compact fields in~\eqref{eq:4} are \(u_c1_{r\le\kappa}g\) and \(g_i=u_i g\).

For Sections~\ref{sec:2}--\ref{sec:11} use \(H\) for this enlarged Gross representative and \(T^c\) for
its translations. The notation \(S,K\) refers to free energy and momentum of soft colors, with
subscripts or a specification of the set when needed. Write \(H_c^f,P_c\) for the core free quantities.
The operator on the core alone is \(H_c(Q)\). The operator on the core and colors \(i<j\) is
\(H_j(Q)\), with \(H_0=H_c\). In particular subsequent soft additions have exactly the form
\[
 H_{\mathrm{old}}(Q-K)+S+\phi(g_{\mathrm{added}}).
 \tag{6}\label{eq:6}
\]
The first two terms are a direct integral on the added configurations. Their sum is self-adjoint and
bounded below by \(S-C_\lambda\). The last term is infinitesimally operator bounded relative to this
sum by the annihilation and creation bounds. This establishes \eqref{eq:6} also on operator domains.

For each interacting system write \(E'\) for its bottom function and \(e_*\)
for its infimum over momentum. The prime here indexes a choice of system.
We write \(\nabla E\) for the physical velocity and \(E''\) for the Hessian.
The momentum dependence in forms is exactly
\[
 H(Q+h)=H(Q)+h\cdot V(Q)+|h|^2/2,\qquad
 V_l=R_l-A_l-A_l^* .
 \tag{7}\label{eq:7}
\]
The velocity here is a form. Minimization in \(h\) gives
\(|\langle V\rangle|\le\sqrt{2\langle H(Q)-e_*\rangle}\) on unit vectors. Application to minimizing
sequences in both directions gives
\[
 |\sqrt{E'(Q)-e_*}-\sqrt{E'(Q')-e_*}|\le |Q-Q'|/\sqrt2 .
 \tag{8}\label{eq:8}
\]

\subsection{Minimum, phase scaling and recoil}

For these systems one has
\[
 e_*=E'(0),\qquad E'(mQ)-e_*\le m^2(E'(Q)-e_*)\qquad(m=1,2,\ldots).
 \tag{8a}\label{eq:8a}
\]
Here \(E'\) denotes a bottom function, not differentiation. First use the original finite-cutoff
representation. Take the Gaussian realization associated to
\(Jh(k)=\overline{h(-k)}\) in each copy. In this realization \(\Omega=1\), the fields for real
vectors (fixed by \(J\)) are multiplication by real Gaussian variables, and the free field form is
\(\|\sqrt r\,\nabla_G z\|^2\), with \(\nabla_G\) the Gaussian gradient. These statements follow by
sending normalized occupation vectors of a real orthonormal basis to products of normalized Hermite
polynomials. The Hermite derivative gives annihilation and the three-term recurrence gives the
field. Since \(e^{-it k_l}\) is real orthogonal for this real structure, its second quantization acts
by substitution on the Gaussian variables. Its generator \(-iP_{f,l}\) is a real derivation.
These descriptions hold first on smooth cylinder polynomials with one-particle data of bounded support,
a form core by truncating sectors and momenta and approximating by tensor products.

For \(z=R_0 e^{i\alpha}\), modulus and phase derivatives are orthogonal in the real squared norm.
For example, if \(X_l=-iP_{f,l}\), the kinetic density is a sum of
\(|X_l R_0|^2+R_0^2|Q_l+X_l\alpha|^2\). The field gradient splits in the same way without \(Q\).
The potential and counterterm see only the modulus. Replacing \(z\) by \(R_0\) at momentum zero
drops the phase terms. Replacing it by \(R_0 e^{im\alpha}\) at \(mQ\) multiplies just those terms by
\(m^2\). Both maps on the complex plane, defined to vanish at zero, are Lipschitz. The chain rule
follows by smoothing near zero, using vanishing of derivatives a.e. on the zero set, or by Sobolev
approximation on the finite Gaussian coordinates. The two form inequalities pass from the core by
lower semicontinuity, using the lower bound at zero on the modulus term in the second one.
Minimizing and passing to the UV limit proves \eqref{eq:8a}, since \eqref{eq:5} gives a common lower bound and the
bottom converges by the shifted inverse norm. No phase of an infinite Gross displacement is needed.

From \eqref{eq:8}, \eqref{eq:8a}, and the fact that \(H_{\mathrm{free}}(Q)\ge\inf_p(|Q-p|^2/2+|p|)\), choose
\(R_*>1\), uniformly for this coupling, so \(E'(Q)\ge e_*+1\) for \(|Q|\ge R_*\).
Apply \eqref{eq:8a} with \(m=\lceil R_*/|Q|\rceil\) for nonzero momentum. This gives
\[
 \frac{|Q|^2}{(R_*+|Q|)^2}\le E'(Q)-e_*\le |Q|^2/2,
 \qquad E'(Q-K)\ge E'(Q)-|Q|\,|K|.
 \tag{8b}\label{eq:8b}
\]
The last inequality uses \eqref{eq:8} on a decrease. In particular \(|\nabla E'(Q)|\le|Q|\) wherever
differentiable. The global minimum property by itself would not imply convexity. We obtain local
positive curvature in Section~\ref{sec:3}.

Write \(E^c\) for the enlarged bottom. The extra free spectator cannot lower \(E\) for \(|Q|<1\)
by~\eqref{eq:8b}, since its energy dominates its momentum in modulus. Thus \(E^c=E\) there and the infima
coincide. If \(d<1/4\), both full systems on the sublevel below \(E_*+d\) satisfy
\(|P|\le 2 R_*\sqrt d\).

\subsection{Restricted graph estimates}

Put \(W_S=1+S\), using all soft colors present. Uniformly in the number of colors and in \(P\), for
every vector \(z\) in a fixed bounded spectral window we have
\[
 \|W_S^p z\|+\|(1+H_c^f)^{1/2}W_S^p z\|+
 \|R W_S^p z\|\le C_p\|z\|
 \quad (p\ge0).
 \tag{9}\label{eq:9}
\]
Here \(R=P-K-P_c\). For the proof let \(A=H_c(P-K)+S\), and \(\Phi=\sum\phi(g_i)\) over the colors
present. The resolvent of \(A\) commutes with \(S\), gains one power of \(W_S\), and maps into the free
form space by~\eqref{eq:5}.
Write \(g_{\mathrm{s}}=\bigoplus_i g_i\) for the soft test over the colors present. On an input
configuration of soft energy \(S\), creation of a quantum of radius \(r\) replaces \(S\) by \(S+r\).
For an integer \(p\ge0\) the scalar kernel thus contains the binomial
\[
 (1+S+r)^p
   =\sum_{\ell=0}^{p}\binom{p}{\ell}(1+S)^{p-\ell}r^\ell .
\]
Deletion replaces \(r\) by \(-r\) in this expansion, with \(S\) still the input energy. On finite
sectors this gives
\[
 \begin{aligned}
 W_S^p a^*(g_{\mathrm{s}})W_S^{-p}
   &=\sum_{\ell=0}^{p}\binom{p}{\ell}a^*(r^\ell g_{\mathrm{s}})W_S^{-\ell},\\
 W_S^p a(g_{\mathrm{s}})W_S^{-p}
   &=\sum_{\ell=0}^{p}(-1)^\ell\binom{p}{\ell}a(r^\ell g_{\mathrm{s}})W_S^{-\ell}.
 \end{aligned}
\]
All weight factors on the right act on the input. Since \(r\le2\) on these supports, both \(\|r^\ell
g_{\mathrm{s}}\|\) and \(\|r^\ell g_{\mathrm{s}}/\sqrt r\|\) are bounded uniformly in the set of colors
for each fixed \(\ell\).
The creation and annihilation bounds on these scalar kernels therefore give a bounded extension of
\(W_S^p\Phi W_S^{-p}W_S^{-1/2}\). Multiplying by \(W_S^{1/2}(A+C)^{-1}\), whose norm is \(O(C^{-1/2})\)
by the lower bound in~\eqref{eq:6}, proves
\[
 \|W_S^p\Phi(A+C)^{-1}W_S^{-p}\|\le C_p' C^{-1/2}
\]
for large \(C\), using the field estimate with \((1+S)^{1/2}\). Thus
\((A+C)^{-1}(1+\Phi(A+C)^{-1})^{-1}\) gains one soft weight and also maps weight \(p\) into the free
form space with weight \(p\). Iterate with \(C\) chosen for the finitely many powers needed, and use
the spectral bound. This proves \eqref{eq:9} for integer \(p\). Since \(S\) commutes with \(R,H_c^f\)
and \(W_S\ge1\), the next integer power bounds each intermediate real power. No high power of \(H_c^f\)
occurs.

\subsection{Smooth functional calculus on the form domain}

We will repeatedly use a smooth multiplier fact. Any smooth compact spectral function of these
Hamiltonians has all momentum derivatives bounded into the free form space, uniformly with the form
norm at the point of evaluation. Indeed on a bounded momentum shift the form norms are uniformly
equivalent, the first two form derivatives are bounded between the form space and its dual by
\eqref{eq:5}, \eqref{eq:7}, and the others vanish. A resolvent on a fixed compact spectral region maps
the dual into the form space with bound \(C(1+|\operatorname{Im}\,z|^{-1})\). For clarity use
the Helffer--Sj{\"o}strand formula with \(R_A(z)=(z-A)^{-1}\),
\[
 \chi(A)=-\pi^{-1}\int_{\mathbb C}\bar\partial\widetilde\chi(z)\,R_A(z)\,d^2z,\qquad
 \widetilde\chi(x+iy)=\theta(y)\sum_{l=0}^m\frac{(iy)^l}{l!}\chi^{(l)}(x),
\]
where \(\theta\) is smooth compactly supported and one near zero. The formula follows from
the scalar Cauchy--Green identity by the spectral theorem. Each derivative of the resolvent inserts
a form derivative between resolvents or differentiates a previously inserted form. For \(l\)
derivatives there are at most \(l+1\) resolvent factors. Since
\(\bar\partial\widetilde\chi=O(|y|^m)\), taking \(m>l+1\) suffices.
Only finite orders are needed in each estimate. The argument applies also to
\(H(P-rn)+r\) on bounded radial intervals and with smooth bounded extensions of the radial variable.

\section{The gapped subsystems}\label{sec:3}

Let \(b=s_j\). We will obtain a positive \(\mu\le1\) and an index \(j_0\) such that for
\(j\ge j_0\), on a neighborhood of \(|Q|\le 0.08\mu\), \(H_j(Q)\) has a simple ground
vector \(\varphi_j(Q)\), real in momentum coordinates. Write \(P_j\) for its projection,
\(E_j\) for the energy and \(v_j=\nabla E_j\). With \(c_g=1/128\), the estimates we prove are
\[
 \begin{aligned}
 &\operatorname{gap}_j\ge c_g b,\quad |v_j|\le |Q|<1/4,\quad
 \|(1+H_c^f)^{1/2}\partial^l\varphi_j\|\le C_l b^{-l/2},\\
 &|\partial^l v_j|\le C_l b^{-(l-1)/2}\quad(l\ge1),\qquad
 |v_j-\nabla E|\le C b^{5/6},\quad 0\le E_j-E\le C\lambda^2 b.
 \end{aligned}
 \tag{10}\label{eq:10}
\]
In particular we can use the weaker derivative exponents \(\beta=0.505,\ \tau=0.01\), replacing
\(l/2\) by \(\beta l\), \((l-1)/2\) by \(\tau+(l-1)\beta\), and \(5/6\) by \(1-\beta\).

\subsection{Starting projection at zero momentum}

For the scalar field at nonzero coupling \(\lambda\neq 0\), the infrared singularity persists at rest. To start
the induction we need the entire spectral subspace
\(1_{[0,b/8]}(H_j(0)-E_j(0))\) to have rank one for all sufficiently large
\(j\). A sequence of single trial states would leave open the possibility
of a second low state. We therefore compare all unit vectors in these
shrinking spectral intervals after displacement.

For comparison, Hasler, Hinrichs and Siebert~\cite{HHS} used compactness
to construct non-Fock ground states at arbitrary coupling for almost every
momentum in the relevant region, with ultraviolet regularity. Here the
ultraviolet limit is already taken. The displacement at positive lower
frequency serves to compare the restricted projections at rest. We then
continue a simple eigenvalue to a common ball of momenta.

Rotate the old copies at each frequency to their coupled direction. This gives one field with
multiplier
\[
 m_j=(u_c^2+\textstyle\sum_{i<j}u_i^2)^{1/2},
 \qquad m_j=0\ (r\le b),\qquad m_j=1\ (r\ge2b).
\]
By \eqref{eq:8a} the other old modes cost at least \(b\) off their vacuum at momentum zero.
Extend any missing part of the single field space by free modes in vacuum. The resulting single-field
operator \(H_j^{\mathrm{ph}}(Q)\) is taken in \emph{original}, UV-renormalized coordinates with coupling
\(m_j g\). Its bottom at zero is the same by~\eqref{eq:8a}, applied also before adding the free modes.
The embedded spectral vectors retain their spectral support. We only use them, since new free modes
below \(b\) could themselves destroy the gap on the extended space.

Let
\[
 h_j^0=m_j\zeta g/r,\quad
 U_j^0=D(h_j^0)D(B)^*,\qquad
 \widehat H_j=U_j^0 H_j^{\mathrm{ph}}(0)(U_j^0)^* .
\]
These forms converge in norm on the free form space to a closed form \(\widehat H\) with equivalent
shifted form norm. To check this, in~\eqref{eq:4} replace the compact source by \(m_j1_{r\le\kappa}g\)
and substitute \(a\mapsto a-h_j^0\). Then \(R\) becomes \(R+\phi(kh_j^0)\), the vector mean
of \(k|h_j^0|^2\) being zero. The free field adds \(-\phi(rh_j^0)+\|\sqrt r h_j^0\|^2\),
the compact source adds \(-2\langle m_j g,h_j^0\rangle\), and \(A_l\) does not change.
All the new field kernels converge both in ordinary and \(1/\sqrt r\)-weighted norm, including
the compact source. The constants converge by integration. The kinetic substitution acts on first
powers on each side of a form. In particular \(\phi(k h_j^0)\) is bounded from the free form space
into the Hilbert space uniformly. The field square-root norms before and after the substitution differ
by at most \(\|\sqrt r h_j^0\|\|z\|\), by the marked-particle formula for field energy.
These triangle inequalities in both directions prove uniform equivalence using~\eqref{eq:5}, even though
\(\|h_j^0\|\) can diverge. Inversion proves convergence of the resolvents and bottoms.

The limiting operator has at most one ground vector up to scalars. In the Gaussian realization at
zero momentum each original cutoff form decreases under modulus. Every \(D(f)\) used here with
\(Jf=f\) preserves positivity in both directions and commutes with modulus in the sense
\(|D(f)z|=D(f)|z|\). On the one Gaussian coordinate along \(f\) it is translation multiplied by
the positive square root of a Gaussian density ratio, as follows by exponentiating the difference
of creation and annihilation. Apply this also to the finite UV shift. Thus the transformed forms
are real and have the modulus property. These properties pass through both form limits on the common
domain. The modulus is in the domain by the free form chain rule.

For completeness the modulus inequality gives a positivity preserving semigroup by minimizing the
shifted resolvent functional against nonnegative data and using the exponential approximation.
A nonnegative ground vector generates an invariant ideal consisting of functions supported where
it is positive. This follows first by domination for functions bounded by multiples of the vector,
then by density. The ideal reduces the self-adjoint semigroup. Its projection preserves the form
domain, so applied to the constant one it gives an indicator of finite free field form.
The Gaussian gradient of such an indicator vanishes by the chain rule applied to its square.
Since \(\ker H_f=\mathbb C\Omega\), the indicator is constant. Every nonzero nonnegative ground
vector is therefore strictly positive. The positive and negative parts of a real ground vector,
being linear combinations of it and its modulus, must themselves be ground vectors if nonzero.
This excludes two orthogonal real ground vectors, and reality proves the asserted simplicity.

\subsection{Compactness with the infrared displacement}

Let \(\xi\) be an embedded unit vector of the indicated spectral space before the transformations,
\(D=H_j^{\mathrm{ph}}(0)-E_j(0)\), and \(L_k=H_j^{\mathrm{ph}}(-k)+r-E_j(0)\). Denote the velocity form
in this representation by \(V\), meaning \eqref{eq:7} transported by \(D(B)\), independent of \(Q\) in
the transport. Then \(L_k\ge r\), \(L_k=D+r-k\cdot V(0)+r^2/2\). On every bounded radial range
\(D+r\le C L_k\) in forms by~\eqref{eq:7} at \(-k\) and the estimate on its mean velocity. In detail
the cross mean on a unit vector is bounded by \(r\sqrt{2\langle L_k\rangle}\), and
\(r^2\le C\langle L_k\rangle\). Also
\[
 \|(D+r)^{-1/2}V_l(0)(D+r)^{-1/2}\|\le C r^{-1/2}
\]
by the mean bound and self-adjoint polarization.

On bounded annuli the weak pull-through identity is
\[
 L_k a(k)\xi=a(k)D\xi-m_j(k)g(k)\xi .
 \tag{10a}\label{eq:10a}
\]
One can derive the resolvent version \eqref{eq:14} of Section~\ref{sec:4} first at finite UV cutoff and then pass to
the limit. In original coordinates an annular mark is bounded on the transported form space by
the free form bound plus the annular norm of \(B\), uniformly in the cutoff. Thus the marked
resolvent outputs converge weakly by testing against the adjoint mark, and the right resolvents
converge strongly. This justifies \eqref{eq:10a} also above \(\kappa\). The same argument applies to
\(D^l\xi\).

For \(b< r<1/4\) put \(T_k=a(k)+h_j^0(k)\). The exact subtraction gives
\[
 L_k T_k\xi=T_k D\xi+h_j^0(k)(-k\cdot V(0)+r^2/2)\xi .
 \tag{10b}\label{eq:10b}
\]
On iteration the \(l\)-th source is acted on by \(L_k^{-l-1}\) with input \(D^l\xi\).
Using the preceding form bounds,
\[
 \|L_k^{-1} V_i(0)D^l\xi\|
 \le C r^{-1/2}\,r^{-1/2}\|(D+r)^{1/2}D^l\xi\|
 \le C r^{-1/2}(b/8)^l .
\]
The first factor uses \(D+r\le C L_k\). The remainder goes to zero in annular \(L^2\)
since \(\|L_k^{-1}\|\le 1/r\) and the annular mark applied to \(D^l\xi\) costs at most
an annulus-dependent constant times \((b/8)^l\) by~\eqref{eq:5}. Therefore
\[
 \|a(k)U_j^0\xi\|=\|T_k\xi\|\le C r^{-1}
 \quad (0<r<1/4)
 \tag{10c}\label{eq:10c}
\]
a.e., with zero below \(b\). This is square integrable at the origin. The cancellation in~\eqref{eq:10b}
keeps both occurrences of \(D\), which matters for a spectral vector.

On a fixed annulus \(\epsilon<r<A\), for sufficiently large \(j\), \(m_j=1\).
Iteration of~\eqref{eq:10a} itself gives
\(-g(k)\sum_{l\ge0}L_k^{-l-1}D^l\xi\).
This series and its first derivatives in \(k\) are bounded there uniformly in \(j\). Indeed
\(\partial_k L_k\) is bounded between the transported form space and its dual by~\eqref{eq:5}, \eqref{eq:7}
on this annulus, the end resolvents supply both form weights, and differentiating gives at most
\(l+1\) terms with geometric decay \((b/(8\epsilon))^l\), up to annulus constants.
For the transformed mark add \((h_j^0-B)\xi\) and apply \(U_j^0\) to the result.
The jump of \(B\) at \(\kappa\) is harmless by subdividing the annulus there.
No derivative across that sphere is asserted.

For the transformed vectors the mean number above \(A\) is at most \(C/A\) by form equivalence.
Below \(\epsilon\) it is at most \(C\epsilon\) by~\eqref{eq:10c}. The total mean number is uniformly
bounded. Discard high sectors and the part outside the annulus with arbitrarily small norm error.
On each remaining fixed sector the marked derivative bounds apply to each variable by symmetry.
Rellich compactness on the finite products of subannuli proves precompactness along \(j\to\infty\).
Every strong limit is a ground vector of \(\widehat H\) by resolvent and bottom convergence and
the shrinking spectral interval. If the original projection had rank at least two along a sequence,
two orthogonal choices would yield two orthogonal limits. This contradicts simplicity.
The projection is nonzero by definition of the bottom. This proves the starting assertion.

\subsection{A moving gap by full recoil and a real energy estimate}

Start at a sufficiently small dyadic \(b_0=s_{j_0}\) as just proved. At zero let
\(D=H_{j_0}(0)-E_{j_0}(0)\) in Gross variables. By \eqref{eq:7}, a complex scalar momentum shift \(z\)
in a unit direction changes the form between two factors \((D+b_0)^{-1/2}\) by at most
\(C(|z|/\sqrt{b_0}+|z|^2/b_0)\). On the circle of radius \(b_0/32\) the reference resolvent
between the positive square roots has bounded norm by the gap. Neumann inversion and integration
give a rank-one analytic projection for \(|z|<c\sqrt{b_0}\), with \(c>0\) independent of \(b_0\).
For real shifts the same form estimate and the min--max bound on the orthogonal complement of the
reference vector give a gap at least \(b_0/32\) after decreasing \(c\).
The same argument works in a complex ball by applying the coordinate estimates and summing.
The eigenvalue varies by \(O(b_0)\). Thus the Hessian is bounded by a constant \(M_0\) on
a real ball of radius \(c\sqrt{b_0}/2\).

At each step lose radius \(4h\) where \(h=\alpha\sqrt b\), \(b=s_j\).
Choose \(\alpha>0\) fixed so \(\sum_{j\ge j_0}4\alpha\sqrt{s_j}<c\sqrt{b_0}/4\).
Assume on the current ball the gap \(c_g b\) and Hessian bound \(M=M_0+1\).
All these balls lie in \(|Q|<1/8\). The gap and Hessian imply
\(\|\partial_l P_j\|\le C b^{-1/2}\) there. Indeed differentiating the simple eigenvalue
in the common form domain in a local real normalized section gives
\[
 (H_j-E_j)\partial_l\varphi_j=-(V_{j,l}-v_{j,l})\varphi_j,\qquad
 2\|(H_j-E_j)^{1/2}\partial_l\varphi_j\|^2=1-\partial_l^2E_j .
 \tag{10d}\label{eq:10d}
\]
Local analyticity at a gapped point follows by inverting its form resolvent on a small contour.
The derivatives are perpendicular to the vector. These are form identities, including when the
right side of the first equation is only a dual vector.

Add color \(j\) or the entire remaining tail. Write \(S,K\) for the added energy and momentum,
\(g_A\) for its coupling, \(H_A\) for the combined Hamiltonian and \(E_A\) for its bottom.
Then \(\|g_A/\sqrt r\|\le C|\lambda|\sqrt b,\ \|g_A\|\le C|\lambda| b\).
We have exactly
\[
 \begin{gathered}
 \Delta^0=H_j(Q-K)+S-E_j(Q)\ge 3S/4,\\
 H_A-E_j=\Delta^0+\phi(g_A),\qquad
 0\le E_j-E_A\le C\lambda^2 b.
 \end{gathered}
 \tag{10e}\label{eq:10e}
\]
These follow from~\eqref{eq:6}, \eqref{eq:8b}, the added vacuum trial and the field expectation bound.
For any unit spectral vector \(\xi\) within \(d'\le b\) of \(E_A\), absorption first gives
\(\langle S\rangle\le C b\), then
\[
 \|\phi(g_A)\xi\|\le 2\|g_A/\sqrt r\|\|S^{1/2}\xi\|+\|g_A\|\le C b,
 \quad \|\Delta^0\xi\|+\|S\xi\|\le C b.
 \tag{10f}\label{eq:10f}
\]
Here \(S\) strongly commutes with \(\Delta^0\), and \eqref{eq:6} supplies the operator domain.
All constants in this induction are independent of the starting scale.

Set \(w=v_j(Q)\), \(t_w(k)=r-k\cdot w\), \(h_A=g_A/t_w\),
\(I_A=\int g_A h_A\) with a sum over the added colors. Define
\[
 \mathcal D_A(w;z)=\int_A t_w(k)\|(a(k)+h_A(k))z\|^2d^3k .
\]
The integral is a nonnegative quadratic form even for the whole tail. It equals the form of
\(S-w\cdot K+\phi(g_A)+I_A\). The trial \(\varphi_j(Q)\otimes D(-h_A)\Omega\) gives
\[
 E_A\le E_j(Q)-I_A+C b^2 .
 \tag{10g}\label{eq:10g}
\]
For the full tail truncate the amplitude at positive frequency and pass only in the expectation.
The exact expectation of the hard energy at \(Q-K\) is \(E_j-w\cdot K+K^2/2\).
The coherent second moment costs at most
\(\int r^2|h_A|^2+(\int r|h_A|^2)^2\le C b^2\).

At distance at least \(h\) from the boundary, condition on the entire new configuration.
For \(S\le h\) use the old gap and Taylor expansion of the scalar bottom. For \(S>h\) use
\eqref{eq:10e}, absorbing a linear error and a bounded multiple of \(b\) into \(C S^2/\sqrt b\).
With \(P_j\) set to zero beyond the ball this gives
\[
 \Delta^0\ge S-w\cdot K+c_g b(1-P_j(Q-K))-C S^2/\sqrt b.
 \tag{10h}\label{eq:10h}
\]
On the spectral vectors of~\eqref{eq:10f}, replacing \(P_j(Q-K)\) by \(P_j(Q)\) costs
\(O(\sqrt b)\) in vector norm, by~\eqref{eq:10d} for \(S\le h\) and \(\|S\xi\|/h\) otherwise.
Consequently
\[
 \langle H_A-E_j+I_A\rangle_\xi
 \ge \mathcal D_A(w;\xi)+c_g b\|(1-P_j(Q))\xi\|^2-C b^{3/2}.
 \tag{10i}\label{eq:10i}
\]
Taking spectral vectors arbitrarily close to the bottom gives
\(|E_A-E_j+I_A|\le C b^{3/2}\).

For one added color, \(\mathcal D_A\) dominates \(3b/8\) times the squared norm off the coherent
vacuum, by ordinary displacement. Its vacuum projection and \(P_j(Q)\) commute.
Their product has rank one. A spectral subspace through \(E_A+c_g b/2\) of dimension at least
two would contain a unit vector perpendicular to this product. On it \eqref{eq:10i} gives a lower bound
\(c_g b-C b^{3/2}\) while \eqref{eq:10g} gives an upper bound \(c_g b/2+C b^2\).
For sufficiently small \(b_0\) this is impossible. We have the next gap \(c_g s_{j+1}\)
at all points at distance at least \(h\) from the previous boundary.

\subsection{Closing the Hessian induction}

We need a uniform estimate on the third derivative of the new energy before assuming its Hessian bound.
At distance at least \(2h\) from the previous boundary put \(D'=H_{j+1}(Q)-E_{j+1}(Q)\).
Test this new operator at \(Q\pm h l\), \(l\) a unit direction. At the displaced points
use~\eqref{eq:10e} and the \emph{old} Hessian bound. Subtracting the affine part gives
\[
 \pm h\,l\cdot(V_{j+1}(Q)-v_j(Q))\le D'+C b .
 \tag{10j}\label{eq:10j}
\]
The same bound holds for the old operator with its own excess. Thus the perturbation at complex
shift \(z l\), after subtracting \(z l\cdot v_j(Q)\), has norm
\(\le C(|z|/\sqrt b+|z|^2/b)\) between the inverse square roots of \(D'+b\).
Use the circle of radius \(c_g b/4\) around zero after centering, for either operator.
The reference sandwiched resolvent is bounded by
\(\sup_{x\in\{0\}\cup[c_g b/2,\infty)}(x+b)/|x-\zeta'|\) on this circle.
At \(x=0\) the ratio is \(4/c_g\). For \(x\ge c_g b/2\) it is at most
\((1+c_g/2)/(c_g/4)=514\).
Inversion for \(|z|\le c'\sqrt b\) gives rank-one contours with centered eigenvalues of
size \(O(b)\). On the real diameter the form bound keeps the orthogonal complement strictly
above the contour and the trial at the center inside the energy margin, on reducing \(c'\).
Hence the branches there are the bottoms. Cauchy's estimate bounds derivatives of order
\(l\ge2\) by \(C_l b^{1-l/2}\), in particular the third by \(C b^{-1/2}\).

Let \(F_j=E_{j+1}-E_j\). In the smaller ball, for a unit direction \(e\) and
\(u=b^{2/3}<h\) we know
\[
 |F_j(Q\pm ue)-F_j(Q)|\le C(b^{3/2}+b u),
\]
since \(I_A\) varies by at most \(Cbu\) by the old Hessian. Use a centered second difference
and a centered first difference with the preceding third derivative bound. On the next ball,
\[
 \begin{aligned}
 \|F_j''\|&\le C\big((b^{3/2}+bu)/u^2+u b^{-1/2}\big)\le C b^{1/6},\\
 |\nabla F_j|&\le C\big((b^{3/2}+bu)/u+u^2 b^{-1/2}\big)\le C b^{5/6}.
 \end{aligned}
 \tag{10k}\label{eq:10k}
\]
The directional second differences control the symmetric Hessian norm. Choose \(b_0\) so the sum
of the first bounds is less than one, using constants for the fixed bound \(M\).
This closes the induction. Equation~\eqref{eq:10e} for the whole tail identifies
the limit of the energies with \(E\), and~\eqref{eq:10k} gives convergence in
\(C^2\) on a common smaller ball.

\paragraph{Curvature at rest.}
For a unit vector \(e\), the minimum at zero gives
\(E(te)-E(0)=t^2 e^T E''(0)e/2+o(t^2)\).
Divide both sides of the bounds in~\eqref{eq:8b} by \(t^2\) and let \(t\to0\).
Then \(2R_*^{-2}\le e^T E''(0)e\le1\).
Rotations intertwine the fibers in~\eqref{eq:1} and hence in the resolvent
limit. Thus \(E''(0)=m_{\mathrm{eff}}^{-1}\mathbf 1\), with
\(1\le m_{\mathrm{eff}}\le R_*^2/2\). By continuity the Hessian stays
positive on a smaller ball.

Abdesselam and Hasler~\cite{AH} obtained joint analyticity in momentum and
coupling and an effective-mass expansion at weak coupling. Their hypotheses
include \(\widehat\rho\ge0\) and \(\widehat\rho/|k|\in L^2\).
The constant ultraviolet multiplier in~\eqref{eq:1} fails this condition.
Hiroshima and Osawa~\cite{HO}
studied the ultraviolet behavior of perturbative mass coefficients with
a positive infrared cutoff. The bound here follows directly from the
dispersion inequality after convergence of the Hessians.

\paragraph{Ground-vector derivatives.}
The contours used for~\eqref{eq:10k} also bound the projections in the core form norm. Indeed
\(1+H_c^f\le C(1+D')\) on the fixed ball by~\eqref{eq:5}. A factor
\((1+D')^{1/2}(D'+b)^{-1/2}\) costs \(b^{-1/2}\), the other inverse square root costs
\(b^{-1/2}\), and the contour length is \(O(b)\).
Apply to the central vector, shrink the disk by a fixed factor to ensure a nonzero overlap,
and normalize on the real diameter. Cauchy estimates followed by the real chain rule and
polarization prove \eqref{eq:10}, including mixed derivatives. A smooth real section exists on a ball by
continuing the local signs along radii, since the momentum kernels are real.

\subsection{Estimates on the final ball}

Fix \(0<\mu\le1\) so \(|Q|\le0.08\mu\) has a fixed positive margin within the common ball,
choosing it also within the region of positive Hessian. We use sufficiently large indices henceforth.
For one color write
\[
 h_j(Q,k)=g_j(k)/(r-k\cdot v_j(Q)),\qquad I_j^e(Q)=\int g_j h_j(Q)\,d^3k .
\]
For all sufficiently large \(j\) we can choose the signs so that
\[
 |E_{j+1}-E_j+I_j^e|\le C b^2,\qquad
 \|\varphi_{j+1}-\varphi_j\otimes D(-h_j)\Omega\|\le C b^{1/2}.
 \tag{11}\label{eq:11}
\]
Here and in estimates on the final ball constants may depend on the now fixed margin.
To prove \eqref{eq:11}, in~\eqref{eq:10h} use this margin in place of \(h\). The last error becomes \(-C S^2\).
With the projection \emph{at} \(Q-K\), \eqref{eq:10f} and \eqref{eq:10g} give for a shell or the tail
\[
 |E_A-E_j+I_A|\le C b^2,\qquad
 c_g b\|(1-P_j(Q-K))\xi\|^2+\mathcal D_A(w;\xi)\le d'+C b^2 .
 \tag{12}\label{eq:12}
\]
Use the projection on the larger common ball and zero outside. Specifically, after adding
the field and completing the square, the expectation of \(H_A-E_j+I_A\) dominates the two
nonnegative terms up to \(C\|S\xi\|^2\). It is at most \(d'+C b^2\) by~\eqref{eq:10g}.
Letting \(d'\downarrow0\) also gives the lower energy bound.
For one color take the new eigenvector. Replacing the old projection by \(P_j(Q)\) now costs
\(O(\sqrt b)\) in norm by~\eqref{eq:10f}, \eqref{eq:10}. The single-color vacuum bound and the two commuting
projections give squared norm \(O(b)\) off the product projection. This proves \eqref{eq:11} since
the squared distance between two suitably signed real unit vectors is at most twice the
squared norm off the corresponding line.
The overlap is real and nonzero throughout the ball for all sufficiently large \(j\), so the sign is
consistent. In particular \eqref{eq:12} implies the bound \(C(d'/b+b^{1-\tau})\) for the squared
projection loss used later.

Compose \(E_j\) with a smooth radial map equal to the identity through \(0.073\mu\),
bounded by \(0.079\mu\), with derivative norm at most one, obtained by tapering the derivative
of the radial length from one to zero. Use \(E_j,v_j\) for the extended energies and their gradients
in the radiation formulas, \(E^x,v^x\) for their limits. The derivative bounds are global.
The energy error of~\eqref{eq:11} with the extended velocity is \(O(b)\) globally and \(O(b^2)\) through
\(0.073\mu\). For the finitely many indices before the starting index use any constant energies
in the \emph{comparison} formulas, with zero velocity. They occur only in the finite upper part of
the ordinary profile shifts. All physical old colors are retained without change.
Choose smooth \(0\le\gamma\le1\), one through \(0.066\mu\) and supported inside \(0.070\mu\).
Write \(G_j(Q)=\varphi_j(Q)\gamma(Q)\), extended by zero.

For now take
\[
 0<d<\min\{2^{-18},\,\mu/4096,\,(\mu/(32R_*))^2\}.
 \tag{12a}\label{eq:12a}
\]
Then \(|P|<\mu/16\) on the low subspace by~\eqref{eq:8b}, and \(\gamma=1\) there and on
\(\mathcal O\). Section~\ref{sec:5} further reduces \(d\) by positive, coupling-dependent bounds.

\section{Marked particles and outgoing observables}\label{sec:4}

Marking one boson means singling out its momentum as an explicit variable while leaving the
remaining bosons in Fock space. With radial measure \(dr\,d\Omega\), the mark of color \(i\) is \(\mathcal A_i z=r a_i(rn)z\) at the
original total \(P\). Extend interval functions by zero to the line and use \(Y=i\partial_r\). The
remaining system sees
\[
 L(r)=H(P-rn)+r,\qquad b_i(r,n)=r g_i(rn),\qquad
 \mathcal A_i H-L\mathcal A_i=b_i .
 \tag{13}\label{eq:13}
\]
The source map multiplies a vector independent of the marked variable. The identity applies with any
old interacting system containing \(i\). For clarity its resolvent meaning, with \(R_A(z)=(z-A)^{-1}\),
is
\[
 \mathcal A_i R_H(z)=R_L(z)\mathcal A_i+R_L(z)b_i R_H(z).
 \tag{14}\label{eq:14}
\]
At finite UV cutoff this follows by marking the free and linear field terms on finite smooth sectors
before the Gross change, which commutes with the soft mark. One justification of extension is to test
the marked equation on finite sectors of the remaining system, an operator core at finite cutoff by the
ordinary field bound. Approximate the resolvent vector in the free graph norm. The tested left side
involving the mark of \(H\) only uses the adjoint mark on a finite-sector test. The marked resolvent
vector itself converges by the free graph bound. This gives~\eqref{eq:14} on inputs in the mark domain.

In passing to infinity, resolvents converge strongly, and the marked outputs are uniformly bounded for
fixed \(i\) by~\eqref{eq:5} and \(s_i N_i/2\le S\). Closedness, or testing against the adjoint mark,
identifies the limit.

On an energy window the identity implies the integrated equation \((i\partial_t-L)\mathcal A_i z_t=b_i
z_t\), \(z_t=e^{-itH}z\), by taking \(H z_t\) also in the mark domain. For the hard ground this gives
\[
 \mathcal A_i\varphi_j=-b_i(H_j(Q-rn)+r-E_j(Q))^{-1}\varphi_j,\qquad i<j.
\]
The denominator is at least \(3r/4\) by~\eqref{eq:8}. The resolvent from the free form dual into the
free form space is \(O(1/r)\) for \(r\le2\) by~\eqref{eq:5} and the spectral theorem. Each
differentiated inverse adds at most one such factor by~\eqref{eq:7}. Hence
\[
 \|(1+H_c^f)^{1/2}\partial_r^l\mathcal A_i\varphi_j\|_{L^2}
 \le C_l s_i^{-l}.
 \tag{15}\label{eq:15}
\]
The bump is interior and \(\|\partial_r^l b_i\|\le C_l|\lambda|s_i^{1-l}\). No mark of a core boson is needed for propagation.

\subsection{A half-line estimate}

We need an estimate uniform in the time at which a packet is prepared.
The position cutoffs below are spectral cutoffs of \(Y=i\partial_r\) on
the whole line, applied after extension by zero. Let \(A(r)\) be a smooth
bounded multiplier between two Hilbert spaces, with bounded derivatives.
The two spaces may carry different weights independent of the marked radius.
If \(P_-,P_+\) project onto opposite half-lines of \(Y\) at distance
\(L_0>0\), then for \(m\ge1\)
\[
 \|P_- A P_+\|\le C_m L_0^{-m}\sup_r\|\partial_r^m A(r)\| .
\]
Indeed, take a smooth step in the intervening gap, equal to one on the
output half-line and zero on the input half-line. Between the projections
we may replace \(A\) by the commutator of the step with \(A\).
In the Fourier representation of the step, translations in \(r\) have
size \(\eta/L_0\). Taylor expansion places the derivatives of the step
next to \(P_+\), where they vanish. The constant part of the transform
drops out of the commutator. For the remainder, the Fourier transform of
the compactly supported step derivative is rapidly decreasing, and division
by \(\eta\) leaves a finite absolute moment of order \(m\).
The integral Taylor remainder gives the asserted operator norm bound.

\paragraph{Propagation at a lower speed bound.}
Let \(p(r)\) be a bounded self-adjoint multiplier and \(B(r)\) a
self-adjoint contraction, both smooth with bounded derivatives. Suppose
\(z_v=e^{-ivp}z_0\), \(Bz_v=z_v\) and \(Bp'B\ge cB^2\).
Fix \(c'<c\), \(U\ge1\), and put \(Z=(Y-y-c'v)/U\).
Choose a decreasing step \(0\le f\le1\) with \(-f'=h^2\),
\(h\in C_c^\infty\), and a second such step \(f_1\) equal to one on
a neighborhood of the transition of \(f\), with transition farther to
the right. For \(J\ge3\) we claim
\[
 \frac{d}{dv}\langle f(Z)\rangle_{z_v}
 \le C U^{-2}\langle f_1(Z)\rangle_{z_v}+C_J U^{-J}\|z_0\|^2 .
 \tag{16}\label{eq:16}
\]
With our sign convention \(i[p,Y]=p'\). Differentiating the expectation
and expanding the commutator as above gives the leading term
\(U^{-1}(p'-c')f'(Z)\). At order \(2\le k<J\) the terms are scalar
multiples of \(U^{-k}p^{(k)}f^{(k)}(Z)\). The remainder has norm at most
\(C_J U^{-J}\|p^{(J)}\|_\infty\). Commuting one \(h(Z)\) to the left
gives the leading operator \(-U^{-1}h(Z)(p'-c')h(Z)\) and further
terms of the same higher orders, with derivatives supported in the transition.

For each term of order \(k\ge2\) insert a smooth cutoff on the other side
of the multiplier, one on a slightly larger transition and supported where
\(f_1=1\). The omitted part gains \(J-k\) powers of \(U^{-1}\) by the
separated estimate. Both localized factors in the resulting form cost at
most \(C\langle f_1(Z)\rangle_{z_v}^{1/2}\).
For the leading term put \(w=h(Z)z_v\). Since \(Bz_v=z_v\),
\(w-Bw=[h(Z),B]z_v\). Applying the same expansion to this commutator gives
\[
 \|[h,B]z_v\|\le C U^{-1}\|\widetilde h(Z)z_v\|+C_J U^{-J}\|z_v\|,
 \qquad \widetilde h^2\le f_1 .
\]
The compressed form satisfies
\(\langle Bw,(p'-c')Bw\rangle\ge(c-c')\|Bw\|^2\).
Since \(\|w\|+\|Bw\|\le C\langle f_1(Z)\rangle_{z_v}^{1/2}\), the cost
of the replacement, including \(U^{-1}\), is bounded by the right side
of~\eqref{eq:16}. This proves the claim without commuting \(B\) with \(Y\).

Use \(d_1=1\) for these fixed multipliers. For the separate scalar case
\(B=1\) suppose \(\|\partial^k p\|_\infty\le C_k d_1^{k-1}\),
\(k\ge1,\ d_1\ge1\). A linear summand translates exactly. When
\(\epsilon=d_1/U\le1\), the localized coefficients of orders \(k\ge2\)
are bounded by \(C_k d_1 U^{-2}\). The cost of localization at order
\(k\) is at most \(C_J U^{-k}U^{-(J-k)}d_1^{J-1}\), since the extra
\(J-k\) derivatives fall on \(p^{(k)}\). The same bound holds for the
Taylor remainder. Thus the two coefficients on the right of~\eqref{eq:16}
become \(C d_1 U^{-2}\) and \(C_J d_1^{J-1}U^{-J}\), respectively.

\paragraph{Iteration.}
Choose \(K+1\) steps \(f_0=f,f_1,\ldots,f_K\) inside a fixed open transition
interval. Each successive step equals one on an enlarged transition of
its predecessor, and all gaps are positive at this fixed order. Write
\(E_l(v)=\langle f_l(Z)\rangle_{z_v}\) and \(M_l=\sup_{0\le v\le U}E_l(v)\).
Integration over a time at most \(U\) gives
\[
 M_l\le E_l(0)+C_l\epsilon M_{l+1}
              +C_{l,J}\epsilon^{J-1}\|z_0\|^2,\qquad l<K .
\]
Substitute successively and use \(M_K\le\|z_0\|^2\). For \(\epsilon\le1\),
\[
 M_0\le\sum_{l=0}^{K-1} C_l'\epsilon^l E_l(0)
          +C_{K,J}(\epsilon^K+\epsilon^{J-1})\|z_0\|^2 .
\]
These are estimates for squared norms. We take \(K\ge2N+2\) and \(J>2N+3\)
before taking the square root. Reversing the variable and step gives the
corresponding upper speed estimate.

In particular, for a scalar phase with \(p'\ge3/4\), propagation from
\(Y\ge y\) to \(Y\le y+t/2-L_0\) at time \(t\ge0\) has norm bounded by
\[
 C_N\min\{1,(d_1/(t+L_0))^N\},\qquad L_0\ge0 ,
 \tag{17}\label{eq:17}
\]
with the value at zero understood as a constant. Indeed, take
\(U=t+L_0,\ c'=5/8\) and all transitions inside \((-1/8,0)\).
The initial expectations vanish, and at the indicated endpoint
\(Y-y-5t/8\le-t/8-L_0\le-U/8\), where \(f_0(Z)=1\).
For \(U<1\) or \(\epsilon>1\) the norm bound follows from unitarity.

\paragraph{Application to a marked boson.}
Measure the following spectral cutoffs relative to \(E_*\), writing
\(\eta(L)\) for \(\eta(L-E_*)\) and similarly for \(H\). Take
\(\eta\in C_c^\infty((-1/32,1/32))\) equal to one on \([-1/64,1/64]\).
In both occurrences in \(L\) extend \(r\) smoothly and boundedly from
a neighborhood of \([0,2]\). In centered coordinates use \(p=F(L)\),
where \(F\) is smooth, compactly supported and equal to the identity
near \([-1/16,1/16]\). This gives the exact evolution on the spectral
support of \(\eta\) after restoring the constant phase. Take \(B\) to
be a spectral cutoff equal to one on \(\operatorname{supp}\eta\) and
supported inside \((-1/16,1/16)\), times a radial cutoff equal to one
on the marked interval and supported where the extension is the identity
and \(r>-1/64\).

The functional calculus of Section~\ref{sec:2} bounds all the multiplier
derivatives. Differentiate \(B(F(L)-L)B=0\) in forms. The terms with a
derivative on either end vanish since \((F(L)-L)B=B(F(L)-L)=0\).
Thus \(Bp'B=B(1-n\cdot V(P-rn))B\). On this support the energy of the
remainder is at most \(E_*+1/16+1/64\), so~\eqref{eq:7}--\eqref{eq:8}
give a lower speed \(1-\sqrt{2(1/16+1/64)}>1/2\).

Set \(y=0,\ c'=1/4,\ U=t+L_0\), with transitions inside \((-1/8,0)\).
For \(z_0=\eta(L)b_i z\) we have \(\|Y^l z_0\|\le C_l|\lambda|s_i^{1-l}\|z\|\).
Each initial step is supported a fixed fraction of \(U\) to the left
of zero. The square root of its expectation is therefore bounded by
\(C_l|\lambda|s_i(s_iU)^{-l}\|z\|\). Use the input norm if \(s_iU<1\).
The iteration now yields
\[
 \|1_{Y\le-L_0}e^{-itL}\eta(L)b_i z\|
 \le C_N|\lambda|s_i(1+s_i(t+L_0))^{-N}\|z\| .
 \tag{18}\label{eq:18}
\]
Reversing time gives the estimate on \(Y\ge L_0\). At \(L_0=0\)
the forward bound extends to \(Y\le t/8\), where \(Z\le-1/8\).
The same proof applies to other initial marks with the stated derivative
bounds. Smooth approximation on a fixed interval gives decay of the
homogeneous low part in \(Y\le o(t)\) for general interval data.
Only the fixed smooth cutoffs enter this argument. The projections of
widths \(d\) and \(\sqrt d\) in Section~\ref{sec:5} will be used in
a norm estimate before projecting in \(Y\).

\subsection{The high-energy part of a mark}

The high part has a useful uniform estimate. Take a smooth compact \(\chi\) equal to one on the entire
low window down to its bottom, supported where \(\eta=1\). Integrate \eqref{eq:14} against the almost
analytic formula for \(\chi\). The first term gives \(\chi(L)\mathcal A_i\). The second, denoted
\(C_i\), satisfies
\[
 \|\partial_r^l C_i\|_{\mathcal H\to L^2(dr\,d\Omega;\mathcal H_{\mathrm{rem}})}
 \le C_l|\lambda|s_i^{1-l}.
 \tag{19}\label{eq:19}
\]
This follows by the resolvent derivative bounds and the scaled bump. Thus on a low vector
\((1-\eta(L))\mathcal A_i=(1-\eta(L))C_i\), including the same derivative bounds. When applying the
identity to a smooth spectral cutoff of arbitrary finite-sector data, the term \(\chi(L)\mathcal A_i\)
vanishes in every previously empty color. This observation will give uniform initial regularity.

\section{The measured radiation and remaining energy}\label{sec:5}

Write \(\mathcal L^c\) for the enlarged low projection space. Work in Gross variables, so for a core
test use the physical laboratory Weyl conjugated by \(D(B)\), that is, \(D(B)^*W_{\mathrm{lab}}D(B)\).
On soft tests there is no change.

We first prove existence of the outgoing Weyl operators on \(\mathcal L^c\).
The operator \(x=i\nabla_P\) is the particle
position and commutes with the Gross change of coordinates. A dense set of low states has
\(\|1_{|x|>t/2}e^{-itH}\psi\|=O_\psi(t^{-1/2})\).
Indeed take a smooth interior energy cutoff of a smooth compact momentum input. Apply the upper-speed
version of~\eqref{eq:16} in each signed coordinate \(P_l\), with evolution \(F(H)\) equal to \(H\) at
low energy. On a slightly enlarged support contained below \(E_*+1/128\) in original energies, the compressed directional
velocity is less than \(1/6\) by~\eqref{eq:7}. Use a step moving at \(1/5\) with transition in
\((0,1/4-1/5)\), \(U=t\). Integration once costs \(O(1/t)\) in probability and the initial tail is
\(O_\psi(t^{-2})\) by the smooth multiplier bound. The six bounds imply the asserted cone.

For smooth compact band tests in the interiors of finitely many intervals, the derivative of the
finite-time outgoing Weyl is its product with \(i\) times the evolved multiplier
\[
 -2\,\operatorname{Im}\sum_\nu\int \overline{u_\nu g(k)}h_\nu(k)e^{-itr+ik\cdot x}\,d^3k ,
 \tag{20}\label{eq:20}
\]
where \(\nu\) can include the core. This is the free cancellation and the scalar field commutator at
finite cutoff. Its integrated identity passes to the limit on finite time intervals by strong
convergence, since the multiplier stabilizes. The factors commute at equal times.

Inside the cone \eqref{eq:20} decays faster than any inverse power by radial integration by parts.
Outside it is \(O(t^{-1})\), by integrating in the polar cosine about \(x\) (the azimuthal average has
uniformly bounded variation for smooth angular data). The derivative on the dense set is integrable.
Unitarity proves existence on \(\mathcal L^c\).

Denote the limits by \(\pi\). They extend to the closed span \(\mathcal K^c\) of their images of
\(\mathcal L^c\) by replacing one limiting Weyl by its finite-time approximant and using the exact Weyl
product. This proves unitarity, the Weyl relations and, by shifting observation time, covariance
\[
 T^c(u,y)\pi(h)T^c(u,y)^*=\pi(R_{u,y}h).
\]
Fix one bounded band with lower endpoint \(\epsilon>0\). Its number is
bounded by \(\epsilon^{-1}\) times its field energy. By~\eqref{eq:5}
and the finite \(L^2\) Gross shift the mean band number on an evolved
low vector is uniformly bounded. The field bound therefore controls
approximation of a test in this band by smooth interior tests, uniformly
in time on \(\mathcal L^c\). The Weyl product gives convergence and
strong continuity on the generated span and then on \(\mathcal K^c\).
We may choose a different band for each test. The estimate need not
be uniform as \(\epsilon\downarrow0\).

\subsection{Band factorization and measured translations}

We give details about the representation on a band. On any finite orthonormal family of modes,
regularity gives the Fock representation with multiplicity by the finite-dimensional
Stone--von Neumann theorem. The sum of the mode means on a low
vector is bounded uniformly by lower semicontinuity under characteristic-function convergence.
Explicitly each finite-mode oscillator matrix unit is an integral of Weyls with a polynomial times
Gaussian kernel by Fourier inversion, so first truncate the positive number sum and then increase the
truncation.

Exhaust the band by an orthonormal basis. The probability of any excitation among modes
\(n+1,\ldots,m\) tends to zero uniformly in \(m>n\) for each fixed low vector by summability of their means. The
limiting projection onto the closed span of vectors eventually vacuum in the basis commutes with all finite-mode Weyls and
the other bands, hence is one on \(\mathcal K^c\). More explicitly, the projection for vacuum
after mode \(n\) is the decreasing limit of the block vacuum projections through \(m\).
On this subspace the first \(n\) oscillator matrix units applied from their vacuum identify
the subspace with the first \(n\) Fock modes tensored with the common vacuum. These identifications
agree under adjoining vacuum modes, yielding the full band Fock factor.
Covariance and irreducibility give
\[
 T^c=T_{\mathrm{rest}}\otimes\Gamma_{\mathrm{band}}(R_{u,y}).
 \tag{21}\label{eq:21}
\]
Indeed the product of the physical translation with the inverse free translation on the band
commutes with all the band Weyls, hence acts on the multiplicity space. It equals the restriction
of the physical translation to the band vacuum and therefore has physical spectral support.
In particular the
measured band energy is bounded by \(H-E_*\), and its momentum by that energy. This applies to disjoint
unions as well, with compatible additive observables. Every core band is vacuum on \(\mathcal L^c\)
since its energy per boson is greater than 1.

Use \eqref{eq:21} on the first \(J\) colors, writing \((S_J^+,K_J^+)\) for their measured translations.
These strongly commute with \(H,P\) and one another across \(J\). In joint spectral calculus define
\[
 S^+=\lim_J S_J^+,\quad K^+=\lim_J K_J^+,\qquad e=H-S^+,\quad q=P-K^+ .
\]
The limits are finite, as all momentum increments are dominated by the energy increments. We have
\(e\ge E^c(q)\) by~\eqref{eq:21} and continuity. The remaining pair commutes with all soft Weyls and
with total translations. Here it suffices to work on the space generated from \(\mathcal L^c\) by soft
Weyls only.

\subsection{No positive excess in the remaining system}

Let \(a_i^+\) denote the annihilation map of the measured factor in~\eqref{eq:21}, written with
original total momentum \(P\) and radial measure as for \(\mathcal A_i\). Denote this radial map by
\(\mathcal A_i^+\). For \(\psi\in\mathcal L^c,\ \psi_t=e^{-itH}\psi\),
\[
 e^{itL}\mathcal A_i\psi_t\rightharpoonup\mathcal A_i^+\psi,\qquad
 \mathcal A_i^+\psi_t=e^{-itL}\mathcal A_i^+\psi .
 \tag{22}\label{eq:22}
\]
In laboratory variables the first statement follows by testing with products of a mode and a physical
vector and differentiating the Weyls for that mode and its imaginary multiple. The first difference
quotient error is \(O(|u|)\) at amplitude \(u\) by the bound on \(\|(N_i+1)\psi_t\|\) from
\eqref{eq:9}, and by~\eqref{eq:21} for the limiting fields. Changing the remaining total momentum to
\(P-k\) gives~\eqref{eq:22}, the second identity following from covariance. The marked limit has
\(L<D_*\) by~\eqref{eq:21}.

For a full color the equation \eqref{eq:13} now yields
\[
 \|\mathcal A_i\psi_t-\mathcal A_i^+\psi_t\|
 \le C|\lambda|\|\psi\|+o_i(1) \qquad (t\to\infty).
 \tag{23}\label{eq:23}
\]
On \(Y\le0\) use the forward equation with \(\eta(L)\) from time zero. The integral is bounded by
\eqref{eq:18} integrated in time, and both homogeneous terms tend to zero. On \(Y>0\) use the equation
from a future endpoint \(t'>t\) backwards to \(t\). After this projection the integral converges in
norm by the reversed \eqref{eq:18}, and \eqref{eq:22} identifies the endpoint weakly. The high part is
bounded by~\eqref{eq:19}.

The vanishing errors are bounded for all times by \(C(\|\mathcal A_i\psi\|+\|\mathcal A_i^+\psi\|)\).
Their squares are summable with weights \(s_i\) by~\eqref{eq:9}, \eqref{eq:21}. As a result for
\(b=s_j\),
\[
 \limsup_{t\to\infty}\langle S_{i\ge j}\rangle_{\psi_t}
 \le 2\langle S^+-S_j^+\rangle_\psi+C_0\lambda^2 b\|\psi\|^2 .
 \tag{24}\label{eq:24}
\]
Indeed multiply the difference on each interval by \(\sqrt r\), bounded by \(\sqrt{2s_i}\), before
summing. Another consequence needed below is
\[
 \|1_{Y\ge R_t}(\mathcal A_i-\mathcal A_i^+)\psi_t\|\to0,\qquad
 \|1_{Y\le 2R_t}\mathcal A_i^+\psi_t\|\to0
 \quad (R_t=\sqrt t,\ i\ \text{fixed}).
 \tag{25}\label{eq:25}
\]
In the backward integral \eqref{eq:18} now has the extra \(R_t\) in its denominator, the high part has
a derivative by~\eqref{eq:19}, and the second assertion is homogeneous propagation.

\subsection{Removing the cloud in the radiation estimate}

The error in~\eqref{eq:24} is too large for fixed large \(|\lambda|\). We prove the stronger estimate
\[
 \begin{gathered}
 \limsup_{t\to\infty}
 \left(\sum_{i\ge j}\|\sqrt r\,(\mathcal A_i+c_i)\psi_t\|^2\right)^{1/2}
 \le \langle S^+-S_j^+\rangle_\psi^{1/2}
       +C d^{1/8}\sqrt b\,\|\psi\|,\\
 c_i=b_i/r,\qquad b=s_j\le d^{3/4}.
 \end{gathered}
 \tag{25a}\label{eq:25a}
\]
Here \(c_i\) is multiplication into the marked space in radial measure, corresponding to
\(g_i/r\) in three-dimensional measure. This is a temporary subtraction at \emph{zero} velocity.
The small parameter will be the size of the energy window. The final channel still uses
\(\nabla E(q)\).

Use \(H_0'=H-E_*\), \(L_0'=L-E_*\), \(\Pi=1_{H_0'<d}\), \(s=s_i\), and
\(T_i'=\mathcal A_i+c_i\). By \eqref{eq:7}, \eqref{eq:13}, on the low input
\[
 (T_i'H-LT_i')\Pi=J_i\Pi,\qquad
 J_i=c_i\big(k\cdot V(P)-r^2/2\big).
 \tag{25b}\label{eq:25b}
\]
This equation is an identity against form tests on the marked side. Indeed \(\mathcal A_i\Pi\)
satisfies the operator equation by~\eqref{eq:14}, while \(c_i\Pi\) maps into the marked form space by
bounded momentum shifts. For \(\delta=d^{1/2}\) the bounds are
\[
 \|(1+L_0')^{-1/2}J_i\Pi\|\le C s,\qquad
 \|1_{L_0'\le\delta}J_i\Pi\|\le C s\sqrt\delta,\qquad
 \|1_{L_0'>\delta}T_i'\Pi\|\le C s/\delta .
 \tag{25c}\label{eq:25c}
\]
The first follows from~\eqref{eq:5}, \eqref{eq:7} and \(\|c_i\|_{L^2(dr\,d\Omega)}\le C\).
For the second, \(\pm V_l(P)\le C(H_0'(P)+\delta)/\sqrt\delta\) by~\eqref{eq:7}.
On a unit vector in the left spectral space at \(P,r,n\), shifting momentum back from \(P-k\)
bounds the mean of \(H_0'(P)\) by \(\delta+r\sqrt{2\delta}+r^2/2\le C\delta\).
Use the form inequality between the two square roots of \(H_0'(P)+\delta\), also on the right
low input, then integrate the marked variable. This is valid even though \(V(P)\) need not act as
an operator on \(\Pi\).
For the third bound integrate the derivative of
\(1_{L_0'>\delta}e^{-u L_0'}T_i' e^{u H_0'}\Pi\) from zero to infinity.
The endpoint at infinity is zero because \(T_i'\Pi\) is bounded for fixed \(i\) and
\(d<\delta/2\). By \eqref{eq:25b} the derivative has norm at most
\[
 C s(1+u^{-1/2})e^{-u(\delta/2-d)}
\]
by the first bound. This integrates to \(C s/\delta\) for the widths considered.
The calculation follows first away from zero by pairing with spectral tests and then by the
integrable bound and strong continuity at zero.

Here is how to use~\eqref{eq:25c} without differentiating narrow spectral cutoffs in the radial estimate.
Write \(Z_i(t)=(T_i'-\mathcal A_i^+)\psi_t\) and keep the \emph{fixed} smooth cutoff \(\eta(L)\)
of~\eqref{eq:18} centered at \(E_*\). Reduce \(d\) so \(\delta<1/64\).
Let \(M=d^{-1/8}\), \(U=M/s\). In the marked space propagate from \(t-U\) to \(t\) on
\(Y\le0\), and from \(t+U\) back to \(t\) on \(Y>0\). For either sign,
\[
 \|Z_i(t)-e^{\mp i U L}\eta(L) Z_i(t\mp U)\|
 \le C(M\sqrt\delta+s/\delta)\|\psi\|.
 \tag{25d}\label{eq:25d}
\]
Indeed on \(L_0'\le\delta\) integrate \eqref{eq:25b}, using~\eqref{eq:22} for the measured term. On the
complement bound both endpoints by~\eqref{eq:25c}, since the measured mark has \(L_0'<d\).
This norm estimate precedes the projection in \(Y\).

For the endpoint with \(c_i\psi_{t\mp U}\), \eqref{eq:18} and its reverse with the initial derivative
bound \(C_l s^{-l}\) give \(C_N(1+M)^{-N}\|\psi\|\) on the respective half-lines.
For the endpoint with \(\mathcal A_i-\mathcal A_i^+\), use the \emph{undisplaced} equation \eqref{eq:13}.
On the left half-line and \(t>U\), the homogeneous error is
\[
 e_i(t)=\|1_{Y\le0}e^{-itL}\eta(L)(\mathcal A_i-\mathcal A_i^+)\psi\|\to0
\]
at fixed \(i\). Only the source integral at elapsed times \(v\ge U\) remains.
On the right half-line propagate backwards from a future endpoint tending to infinity.
The endpoint difference tends weakly to zero by~\eqref{eq:22}, and the projected integral converges
in norm. For both source integrals use~\eqref{eq:18} with one extra power, obtaining at most
\(C_N\int_U^\infty s(1+sv)^{-N-1}dv\,\|\psi\|\).
In total, for each fixed \(i\) with \(s\le d^{3/4}\),
\[
 \limsup_{t\to\infty}\|Z_i(t)\|
 \le C(M\sqrt\delta+s/\delta+M^{-1})\|\psi\|
 \le C' d^{1/8}\|\psi\|.
 \tag{25e}\label{eq:25e}
\]
To sum, use the proof of~\eqref{eq:23}, adding \(\|c_i\psi_t\|\). It bounds
\(\|Z_i(t)\|\) at \emph{all} times \(t\ge0\) by
\(C\|\psi\|+C(\|\mathcal A_i\psi\|+\|\mathcal A_i^+\psi\|)\).
The squared majorant is summable with weights \(s_i\). Thus the fixed-index limsups can
be summed, despite \(U\) depending on the index. By \(r\le2s_i\), the triangle inequality
and \eqref{eq:21} this proves \eqref{eq:25a}.

\subsection{Localization and exclusion of an excess}

Suppose \(e>E^c(q)\) on a nonzero part of \(\mathcal L^c\).
Use a countable cover to localize the excess at a scale \(0<a\le d\)
so that \(5a/4\le e-E^c(q)\le3a/2\). The choice of \(d\) must work
even when \(a/d\) is arbitrarily small.
Take \(J\) large enough to retain a nonzero vector also satisfying \(S^+-S_J^+\le a/1024\).
In \eqref{eq:21} take a nonzero coefficient in the first \(J\) radiation variables and tensor it with
their vacuum. The residual observables and the outside restriction act on the other factor,
so their localization persists. The coefficient remains low because the removed measured
energy is nonnegative. Normalizing yields \(\xi\in\mathcal L^c\) with
\[
 S^+\le a/1024,\qquad a\le H-E^c(P)\le2a
 \quad\text{in spectral support}.
 \tag{26}\label{eq:26}
\]
Indeed \(|P-q|\le S^+\), both bottoms are below \(D_*\), and \eqref{eq:8} bounds the energy
difference by \(\sqrt{2d}|P-q|\).

Fix \(M_0'=2^{16}\) and choose dyadic \(b=s_j\in[M_0'a,2M_0'a)\).
Choose \(d\) sufficiently small that \(2M_0'd\le d^{3/4}\) and all such indices are in
the range of~\eqref{eq:10}--\eqref{eq:12}. In what follows \(z=e^{-itH}\xi\) and \(S,K\) refer to the entire
physical tail \(i\ge j\). Write \(D_P=H-E^c(P)\) and define the self-adjoint contraction
\[
 C_j=\gamma(P-K)P_j(P-K)
\]
by zero extension. It acts on the old modes at the indicated argument. By \eqref{eq:10f}, \eqref{eq:12} applied
fiberwise with \(d'=2a\), and \(\gamma=1\) with a fixed margin around \(|P|\le\mu/16\),
\[
 \|Sz\|\le C b,\qquad
 \|(1-C_j^2)z\|\le
 \sqrt{(2a+C b^2)/(c_g b)}+C b\le 1/8 .
 \tag{26a}\label{eq:26a}
\]
The cutoff loss uses \(|K|\le S\). The limiting constant in the last bound is at most
\(\sqrt{2/(c_g M_0')}=1/16\), and we reduce \(d\) once more as needed.

The diagonal part in~\eqref{eq:6} commutes with \(C_j\). Its commutator with the tail interaction
on \(z\) costs \(C b^{3/2}\). More explicitly, a creation or deletion changes \(C_j\) by
at most \(C b^{-1/2} r\) in operator norm by~\eqref{eq:10}. The absolute sector kernels for the
commutator are therefore bounded by those of the scalar creation and annihilation with test
\(C b^{-1/2}r |g_A|\) acting on the pointwise norms of the old vectors. Their bound is
\[
 C b^{-1/2}\big(\|\sqrt r g_A\|\|S^{1/2}z\|+\|r g_A\|\big)\le C b^{3/2}.
\]
The diagonal operator domain is invariant under the decomposable contraction, so \eqref{eq:6} permits
this commutation. We conclude from~\eqref{eq:26}, \eqref{eq:26a} that
\[
 \langle C_j z,D_P C_j z\rangle
 \ge a-2a\|(1-C_j^2)z\|-C b^{3/2}
 \ge 3a/4-C b^{3/2}.
 \tag{26b}\label{eq:26b}
\]

Conversely the old Hamiltonian on \(C_j z\) is exactly \(E_j(P-K)\).
Taylor expand that scalar between \(P\) and \(P-K\) on the support of the cutoff,
and apply the energy estimate \eqref{eq:12} at \(P\) with \(w=v_j(P)\). Since \(\|S C_j z\|\le C b\),
\[
 \langle C_j z,D_P C_j z\rangle\le\mathcal D_A(w;C_j z)+C b^2 .
 \tag{26c}\label{eq:26c}
\]
The form on the right includes the integral over total momentum. Moving \(C_j\) through the
annihilation map in its square root costs at most
\[
 C b^{-1/2}\left(\int_A r^3\|a(k)z\|^2d^3k\right)^{1/2}\le C b
\]
because \(r\le2b\) and \(\langle S\rangle\le C b\).
The multiplier after deletion acts at the remaining configuration and is contractive.
The shift commutes with it. Replacing \(g_A/t_w\) by \(g_A/r\) in this norm costs
\(C\sup|w|\sqrt b\le C\sqrt{db}\) by~\eqref{eq:8b}, \eqref{eq:10}, \eqref{eq:12a} and the low sublevel bound.
Indeed \(|w|\le |P|\le 2R_*\sqrt d\). Using \(t_w\le 5r/4\), \eqref{eq:25a} and \eqref{eq:26} gives
\[
 \limsup_t\mathcal D_A(w;C_j z)^{1/2}
 \le \sqrt{5/4}\sqrt{a/1024}+C(d^{1/8}\sqrt b+b).
 \tag{26d}\label{eq:26d}
\]
All constants here are independent of \(a,d,t\) in the indicated ranges.
Since \(b/a<2M_0'\), after division by \(\sqrt a\) the last errors are bounded by
\(C(\sqrt{2M_0'}d^{1/8}+2M_0'\sqrt d)\). The errors \(C b^{3/2}/a\) and \(C b^2/a\)
also tend to zero uniformly. Fix a positive \(d=d(\lambda)\) so the right side of~\eqref{eq:26d}
is at most \(\sqrt a/4\), and the last errors in~\eqref{eq:26b}, \eqref{eq:26c} are each at most \(a/8\).
Then \eqref{eq:26b} is incompatible with \eqref{eq:26c}. This proves
\[
 H-S^+=E^c(P-K^+),\qquad |P-K^+|<\mu/16
 \quad\text{on }\mathcal L^c .
 \tag{27}\label{eq:27}
\]
The scale \(b\) need not be smaller than the hypothetical excess. Taking it larger by a fixed
factor is what retains a large component in the old ground state. The window was chosen uniformly
before deciding whether the excess occurs.

\section{Preparing a vector at a late time}\label{sec:6}

The preparation of a low-energy state determines the uniform bounds needed in the comparison dynamics.
Fix a unit vector \(\psi\) in the dense class of interior smooth energy cutoffs of finite-sector smooth
packets with compact total momentum, supported inside finitely many soft intervals and with arbitrary
smooth finite core data. The energy cutoffs exhaust the open low space. In each soft interval choose a
smooth \(p_i\) supported in the interior, \(0\le p_i\le1\), one on the supports of \(g_i\) and of the
input packets there. They may be chosen one on slightly enlarged supports, with uniform scaled
derivative bounds depending on the packet. All marks of \(\psi_t\) are supported in these original
closed supports, since the orthogonal frequency region has conserved number in fixed total momentum.
This property follows directly from~\eqref{eq:6}.

\subsection{A finite isometric separation}

At radius \(R=\sqrt t\), take a smooth step \(F_0\) zero through 1 and one from 2, with values in
\([0,1]\). In each color \(i<J\) let \(B_R\) be the compression of \(F_0(Y/R)\) to the interval. Define
an isometric column
\[
 j_R=(\cos(\pi B_R/2),\,\sin(\pi B_R/2))=(j_0,j_\infty).
\]
Here the trigonometric functions act on the compressed step, so
\(j_R^*j_R=1\) on the interval. The two outputs represent the modes
near the particle and the extracted radiation, respectively.
All other colors and the core remain in the near factor. Let \(\mathcal T_{J,R}\) be its second quantization on these colors. Write \(S_o,K_o\) for the energy and momentum on
the extracted factor and \(Q_0=P-K_o\). We prove
\[
 \lim_{J\to\infty}\limsup_{t\to\infty}
 \langle H(Q_0)-E^c(Q_0)\rangle_{\mathcal T_{J,R}\psi_t}=0 .
 \tag{28}\label{eq:28}
\]
The operator \(H(Q_0)\) here acts on the whole near system.

For fixed \(J\) the expected energy of \(H(Q_0)+S_o\) on the split vector differs from \(\langle
H\rangle_\psi\) by \(o_t(1)\). In fact for the one-particle multipliers \(r,k_l\) the differences
through the column are \(O(R^{-1})\) by differentiating the full-line step and using Duhamel on the
compressed trigonometric functions. On \(m\) split slots the difference is at most \(Cm/R\) by
telescoping. At fixed \(J\), \(m\le C_J S\) and \eqref{eq:9} applies.

The kinetic square follows by comparing the two first-power vectors. For the linear Gross terms in
\eqref{eq:4} use the same first-power difference against \(A_l\psi_t\), bounded by~\eqref{eq:5}.
Core-only forms commute through the isometry, also for the pair terms by approximation. For the compact
fields the error in the one-particle tests is \(o_t(1)\) since \(j_0g_i\to g_i,\ j_\infty g_i\to0\).
Apply the fixed-color number bound. This proof of energy transfer is in expectations.

\paragraph{Convergence of the extracted observables.}
Fix \(J\) and a bounded real multiplier \(p\) on the first \(J\) colors.
Let \(D_o(p),D_+(p)\) denote the extracted and measured second quantizations.
For every \(\psi\in\mathcal L^c\) we have convergence in norm as \(t\to\infty\),
\[
 \|D_o(p)\mathcal T_{J,R}\psi_t-\mathcal T_{J,R}D_+(p)\psi_t\|\to0 .
 \tag{29}\label{eq:29}
\]
First, on each of these colors,
\(j_\infty\mathcal A_i\psi_t-\mathcal A_i^+\psi_t\to0\) in norm by~\eqref{eq:25}, since
\(\sin(\pi B_R/2)\le C B_R\) and \(1-\sin(\pi B_R/2)\le C(1-B_R)\), with the corresponding norm
inequalities by functional calculus. Compression only lowers the full-line estimates. Marking the
extracted output is precisely this first map followed by the isometry on the remainder.

For the next mark abbreviate \(C_i=j_\infty\mathcal A_i\) and
\(A_i^+=\mathcal A_i^+\) in this paragraph only. On the remaining slots
the difference splits as
\[
 C_l C_i-A_l^+A_i^+
   = C_l(C_i-A_i^+)+(C_l-A_l^+)A_i^+ .
\]
For the first term interpolate the one-mark convergence with a full soft
weight on the remainder. This weight is bounded by~\eqref{eq:9} and the
fixed-band number bound for the extracted mark, and by~\eqref{eq:21}
and~\eqref{eq:9} for the measured mark, whose remainder is still low.
The error thus tends to zero with half a soft weight, enough to apply
\(C_l\) at fixed \(J\).

For the second term, at almost every first marked momentum \(k\),
\eqref{eq:22} gives a fixed low input evolved in the remaining momentum
coordinate \(P-k\), times the free phase. The column is independent of
\(P\). The one-mark result on this input and the uniform low-space bounds
at fixed \(J\) give convergence by dominated convergence in \(k\).

In the square of the extracted norm the equal-slot term has multiplier
\(p^2\) and requires one mark. The distinct-slot term has multiplier
\(p\otimes p\) and requires two, even when the colors coincide. Both
therefore have the measured limits, also for signed momentum multipliers.
The mixed inner product in~\eqref{eq:29} uses the one-mark convergence
with second input \(D_+(p)\psi\), which stays low by~\eqref{eq:21}.
This proves~\eqref{eq:29}.

Duhamel with \(p\) a linear combination of \(r,k_l\) proves convergence of the corresponding joint
characteristic functions, including \(P\) which passes exactly. The inputs \(e^{ivD_+(p)}\psi\) stay
low and all bounds are uniform for fixed \(J\).

Consequently \(Q_0\) has limiting distribution \(P-K_J^+\). We can pass to the expectation of
\(E^c(Q_0)\) as well. The split occupation is bounded in every moment for fixed \(J\) by~\eqref{eq:9},
\(P\) is bounded, and \(E^c(Q)\) is continuous between \(E_*\) and \(E_*+|Q|^2/2\). The extracted
energy expectation tends to \(\langle S_J^+\rangle\) by~\eqref{eq:29}. Taking \(J\to\infty\),
\eqref{eq:27} proves \eqref{eq:28}. More explicitly, the inner limit of the near excess expectation is
\[
 \langle H-S_J^+-E^c(P-K_J^+)\rangle_\psi .
\]
In joint spectral calculus \(S_J^+\le d\) on the low space and \(|P-K_J^+|\le \mu/16+d\), so dominated
convergence applies. The closed-set upper bound for the same weak convergence shows the probability of
\(|Q_0|\ge 0.063\mu\) tends to zero in the iterated limit.

\subsection{Retaining the ground vector in the first colors}

From here on \(a\) is an integer preparation index. Fix it large, put
\(b=s_a\) and split only \(i<a\), writing \(\mathcal T_{a,R}\) for this
map. The radiation coordinates now include the unsplit tail, with one copy
of every soft color. Thus \(Q_0\) subtracts only the extracted momentum,
whereas \(Q\) below subtracts the momentum of the full radiation configuration.
\[
 \begin{gathered}
 S=d\Gamma(r),\qquad K=d\Gamma(k),\qquad Q=P-K,\\
 (G_a z)(P,\{k\})=G_a(Q)z(P,\{k\}).
 \end{gathered}
\]
The target of \(G_a\) also has the core and near colors \(i<a\). We claim
\[
 \liminf_{t\to\infty}\|G_a^*\mathcal T_{a,R}\psi_t\|^2
 \ge 1-C b^{1-\tau}.
 \tag{30}\label{eq:30}
\]
To see this temporarily split through \(J>a\). On the resulting vector project to \(|Q_0|\le 0.063\mu\)
and to near excess \(\le d'\le b\). For fixed \(d'>0\) the loss tends to zero in the iterated limit by
\eqref{eq:28}. Use \eqref{eq:12} with the entire near tail \(i\ge a\) at \(Q_0\). The projection on the
old ground vector is evaluated at \(Q_0-K_{\mathrm{tail,near}}\). Both copies of the tail momentum
enter its argument. In full,
\[
 Q_0-K_{\mathrm{tail,near}}
  =P-K_{\mathrm{old,rad}}-K_{\mathrm{tail,rad}}-K_{\mathrm{tail,near}}.
\]
The cutoff \(\gamma\) there is one except for squared norm \(O(b^2)\) by the \(0.003\mu\) margin and
\(\|S_{\mathrm{tail,near}}\xi\|\le Cb\). The retained squared norm is thus at least
\(1-C(d'/b+b^{1-\tau})\) in the iterated limit.

To undo the extra split, commute the smooth compact operator multiplier \(\gamma^2 P_a\) through it. At
fixed \(J,a\), total tail momentum differs by \(O_J(R^{-1})\) on the input by the column estimate and
\eqref{eq:9}. Fourier inversion and Duhamel give \(o_t(1)\) for the multiplier since its Fourier
transform has an integrable first moment in norm and the input momentum phases preserve the number
bounds. The resulting quantity no longer depends on \(J\). Let \(d'\downarrow0\). This proves
\eqref{eq:30} without estimating any previously emitted tail energy by \(o(b)\).

For exact half-line support we now take the trigonometric functions on
the line \emph{before} compression. The resulting column on the old slots
is a contraction.
Let \(\mathfrak e_i\) be extension by zero from \(I_i\) to the full radial line, and put \(\theta_0=\pi
F_0/2\). On each old color use the column
\[
  (\mathfrak e_i^*\oplus\mathfrak e_i^*)
  \begin{pmatrix}\cos\theta_0(Y/R)\\ \sin\theta_0(Y/R)\end{pmatrix}\mathfrak e_i .
\]
Let \(J_R^h\) be the second quantization of their direct sum with the identity on untouched factors.
For each fixed \(a\),
\[
 \|(J_R^h-\mathcal T_{a,R})\psi_t\|=o_t(1).
 \tag{30a}\label{eq:30a}
\]
Indeed, for an interior smooth \(p_i^0\) equal to one on the original supports,
\[
 B_R\mathfrak e_i^*p_i^0-\mathfrak e_i^*p_i^0 F_0(Y/R)
   =\mathfrak e_i^*[F_0(Y/R),p_i^0] .
\]
This costs \(C/(R s_i)\) by Fourier translation and scaled derivatives. Integrate the exponentials and
move \(p_i^0\) back past the full-line trigonometric functions at the same cost. Telescope with
\eqref{eq:9} on the old slots.

Let \(P_{\mathrm{int}}\) apply \(\Gamma(p_i)\) on the extracted colors \(i<a\). For fixed \(a\) it
costs \(o_t(1)\) on this vector. Indeed \([p_i,B_R]=O(1/(R s_i))\) by the translation formula for a
smooth step, and the corresponding full-line estimate holds for the sine and cosine in \(J_R^h\).
Telescope on slots where \(p_i\) initially acts as one. We take
\[
 z_a=\psi_{t_0},\qquad \xi_a=P_{\mathrm{int}}G_a^* J_R^h z_a,\qquad
 R=\sqrt{t_0}\ge10 T_a,\qquad T_j=s_j^{-9/8}.
 \tag{31}\label{eq:31}
\]
For each \(a\), take \(t_0=t_0(a)\) sufficiently large that \eqref{eq:30} loses at most an additional
\(b^{1-\tau}\) and both the error in~\eqref{eq:30a} and the insertion error are smaller than \(b\). It
can be arbitrarily large beyond this requirement.

\subsection{Uniform bounds for the prepared packets}

We record the bounds on the resulting packets. Norms include all parameters. We write \(O_N(b^N)\) for a rapid bound,
valid for every positive integer \(N\) with a constant that may depend on \(N\). For all \(p\),
\(\|(1+S)^p\xi_a\|\le C_p\). For \(s=s_i,\ L_s=s^{-1-0.01}\),
\[
 \begin{aligned}
 i\ge a:\quad &\|1_{Y\le C L_s}\mathcal A_i\xi_a\|\le C' s^{-0.01},\\
 &\|1_{Y<-L}\mathcal A_i\xi_a\|\le C_N(sL)^{-N}
      &&(L\ge L_s),\\
 i<a:\quad &\|1_{Y\le T_a-L}\mathcal A_i\xi_a\|
       \le C_N[s_i(T_a+L)]^{-N} &&(L\ge0).
 \end{aligned}
 \tag{32}\label{eq:32}
\]
In the first estimate \(C>0\) can be chosen arbitrarily and fixed, and \(C'\) may depend on it. A fixed
factor change in \(L_s\) is allowed. The constants may depend on the starting \(\psi\) and are uniform
in \(a,t_0\). At a single fixed \(a\) smooth finite packets supported inside finitely many bands also
satisfy these bounds with packet-dependent constants.

To see the moment bound, compare the energy of a color with its occupation
times \(s_i\). The frequencies within the interval differ by a factor at
most four. In each sector the column preserves the sum of the near and
outgoing counts, and \(G_a^*\) commutes with the remaining energy.
Equation~\eqref{eq:9} therefore gives every fixed soft moment uniformly.

\paragraph{Unsplit colors.}
Here \(b=s_a\) and \(s=s_i\le b\). Apply~\eqref{eq:13} from time zero.
The original finite data occupy only finitely many colors. In sufficiently
late colors the term involving the original mark in~\eqref{eq:19} vanishes.
After the initial smooth energy cutoff the low mark thus has \(l\)-th
radial derivative bounded by \(C_l s^{1-l}\). The high part at any time
has the same bound by~\eqref{eq:19}.

For \(Y\le C L_s\) the low source integrated up to elapsed time
\(8C L_s\) costs at most \(C'sL_s=C's^{-0.01}\). At greater elapsed
times \(v\) use the cone \(Y\le v/8\) in~\eqref{eq:18}. For \(Y<-L\)
the integral over all elapsed times is bounded by
\[
 C_N\int_0^\infty s(1+s(v+L))^{-N-1}\,dv
 \le C_N'(1+sL)^{-N}.
\]
These bounds are independent of \(t_0\). The initial term has the
homogeneous estimate, and the high part has the indicated tails by
its derivative bounds. The old column on the remaining slots is
independent of the mark. For \(G_a^*(P-K)\) each radial derivative
costs \(O(b^{-\beta})\) by~\eqref{eq:10}. Spend a fixed fraction of
\(L_s\) or \(L\) in the separated multiplier estimate. Since
\(b^{-\beta}\le s^{-\beta}\) and \(L_s=s^{-1.01}\), increasing the order
absorbs the unlocalized single-color mark bound \(Cs^{-1/2}\).

\paragraph{Extracted colors.}
For \(i<a\) the full-line sine in \(J_R^h\) has spectral support
\(Y\ge R\) before restriction. The interior factor \(p_i\) permits
zero extension after restriction, and \(p_iG_a^*\) has derivatives of
order \(l\) bounded by \(C_l b^{-l}\). Since \(R=\sqrt{t_0}\ge10T_a\),
the gap to \(Y\le T_a-L\) is at least \(0.9(R+L)\). The transfer norm
on the mark is at most \(C_n[b(R+L)]^{-n}s_i^{-1/2}\).
Indeed \(b(R+L)\ge10^{8/9}(R+L)^{1/9}\) and
\(s_i^{-1/2}\le b^{-1/2}\le((R+L)/10)^{4/9}\).
Thus \(n\ge9N+4\) suffices for the last line of~\eqref{eq:32},
however large \(t_0\) is.

Remaining soft energy weights commute with the marked \(Y\).
Interpolate each rapid estimate, first increasing its order, with
the unlocalized estimate at a higher remaining weight.
On the prepared family this gives
\[
 \begin{aligned}
 \|W_{S,\mathrm{rem}}^p \mathcal A_i \xi_a\|&\le C_p s_i^{-1/2},\\
 \|W_{S,\mathrm{rem}}^p 1_{Y\le C L_s}\mathcal A_i \xi_a\|
      &\le C_{p,C}s^{-0.02}\qquad(i\ge a).
 \end{aligned}
 \tag{33}\label{eq:33}
\]
The first inequality holds for every color. For the second use weight
\(50p+1\) or higher in the first. The interpolated loss is at most
\(0.01+(0.5-0.01)/50=0.0198<0.02\).
No derivative of \(\psi_{t_0}\) in total momentum enters these estimates.
The prepared vectors are supported in \(|P|\le\mu/16\).

\section{Radiation coordinates and finite rotations}\label{sec:7}

Use a comparison Fock space over the soft colors, initially with all \(q\in\mathbb R^3\). A sectorwise
change of variables \(P=q+K\) has Jacobian one. In the \(P\) coordinates write
\[
 Q=P-K,\quad L_j=E_j(Q)+S,\quad \Phi_i=\phi(g_i),\qquad
 M_j=L_j+\sum_{i\ge j}\Phi_i .
\]
The extensions of Section~\ref{sec:3} are used here. In the \(P\) coordinates define skew generators
and rotations by
\[
 \begin{aligned}
 h_i(Q,k)&=\sum_d w_{id}(k)c_{id}(Q),\\
 B_i&=\sum_d\left[a_i^*(w_{id})c_{id}(Q)-c_{id}(Q)a_i(w_{id})\right],\qquad D_i=e^{B_i}.
 \end{aligned}
 \tag{34}\label{eq:34}
\]
These \(B_i\) are unrelated to the core Gross function \(B\). Expand
\((g_i/r)\sum_{l\ge0}(n\cdot v_i(Q))^l\) in ordered coordinate indices, including the constant term.
The coefficients and tests are real. With scaled seminorms of \(w\) given by the \(L^2(dp\,d\Omega)\)
norms of finitely many derivatives in \(p\) of \(s_i^{3/2}p\, w(s_i p n)\), the sums of products of
these seminorms with \(\|\partial^l c_{id}\|_\infty\) are bounded by
\[
 C\quad(l=0),\qquad C_l s_i^{-\tau-(l-1)\beta}\quad(l\ge1).
 \tag{35}\label{eq:35}
\]
Indeed each undifferentiated velocity component costs at most \(1/4\) with three choices, polynomial
degree factors are summable, and \(d'\) differentiated factors cost exponent
\(d'\tau+(l-d')\beta\le\tau+(l-1)\beta\). The coefficient in a creation term is evaluated before the
creation.

Write \(D_{a:m}=D_{m-1}\cdots D_a\). Let \(\Lambda_m\) be the product for \(0\le i<m\) of the ordinary
displacements \(D(h_i(q))\) at fixed \(q\), using the coordinate identification throughout. For
\(p\ge0,\ |u|\le1\),
\[
 \|W_S^p e^{u B_i} W_S^{-p}\|\le \exp(C_p|u|\sqrt{s_i}).
 \tag{36}\label{eq:36}
\]
The finite \(i\)-occupation vectors are analytic for \(B_i\) since the \(n\)-fold norm bound from
occupation \(m\) is \(C^n\sqrt{(m+n)!/m!}\). Thus the closure is skew-adjoint.

For \eqref{eq:36}, changing a slot changes the weight by at most \(C_p s_i(1+S)^{p-1}\) on the smaller
configuration. Taking absolute kernels and using \(N_i\le 2S/s_i\) bounds the commutator times the
inverse weight by \(C_p\sqrt{s_i}\). Integrate the weighted evolution. This works first with number
truncations which converge on the analytic core. Uniform bounds pass by closedness and convergence in
smaller weights by interpolation. The same argument works at fixed \(q\).

\paragraph{Uniformity of the products.}
Fix \(M_{\rm rot}<\infty\). Consider any finite ordered product of
\(e^{uB_i(P)}\) with real \(|u|\le1\) and at most \(M_{\rm rot}\)
occurrences of each index, counting partial and inverse rotations.
All product constants below may depend on this bound and on the fixed
coupling. By~\eqref{eq:36} the norm at weight \(p\) is at most
\(\exp(C_p M_{\rm rot}\sum_{i\ge0}\sqrt{s_i})\), independently of the
number of distinct colors. If \(\rho\) is the smallest scale in the
product, its derivatives of order \(l\) in \(P\) cost at most
\[
 C_{p,l}\rho^{-0.52l}\quad\text{from weight }p+l\text{ to }p.
 \tag{37}\label{eq:37}
\]
By~\eqref{eq:35} and the single-color number bound, a generator
derivative of order \(k\ge1\) costs
\(C_k s_i^{-1/2-\tau-(k-1)\beta}\) and one soft weight. Duhamel's
formula inserts \(d'\le l\) such derivatives of total order \(l\).
Use~\eqref{eq:36} on the intervening products. For each insertion
the sum over indices is geometric, with at most \(M_{\rm rot}\) choices
per index. The total exponent is
\(d'(0.5+\tau)+(l-d')\beta\le0.51l\), which gives~\eqref{eq:37}.
Difference quotients on higher weights, or number truncation followed
by these bounds, justify the derivatives. At fixed \(q\) the first
derivative of the analogous product of ordinary shifts on a smooth
packet costs \(C(1+\rho^{-0.52})\) in any fixed weight.

The maps
\[
 \mathcal J_a=\operatorname*{s-lim}_{m\to\infty}\Lambda_m^* D_{a:m}
 \quad\text{are isometries},\qquad
 \mathcal J_a\Lambda_a\to1\quad\text{strongly}.
 \tag{38}\label{eq:38}
\]
To prove this telescope on smooth finite packets supported on finitely many colors. For large \(i\) the
pre-step state \(z=D_{a:i}\xi\) is vacuum in \(i\). The laboratory generator additionally translates
the argument \(P\) by \(\mp k\), and changes a coefficient by at most the derivative cost times
\(2s_i\). The fundamental theorem of calculus in \(P\), followed by creation and annihilation bounds
and \eqref{eq:35}, gives a difference of the two shifts bounded by
\[
 C s_i\big(\|\nabla_P z\|+(1+s_i^{-\tau})\|z\|\big)
\]
on this vacuum input. To see the momentum accounting, relative creation contributes
\(w_{id}(k)c_{id}(Q+k)z(P,\mathrm{rem})\) at the output \(Q\), with symmetrization understood.
Laboratory creation contributes \(w_{id}(k)c_{id}(Q)z(P-k,\mathrm{rem})\). For annihilation the
arguments of the input are \(P\) and \(P+k\), respectively, with coefficient at the post-deletion
\(Q\). This gives a Lipschitz difference and a translation difference.

The generator difference has \((1+N_i)^{1/2}\) on both input norms. Along the intermediate ordinary
displacement in Duhamel, at fixed \(q\) the new slot is coherent with uniformly bounded number moments
and differentiated amplitude of norm \(O(s_i^{-\tau})\). This gives the displayed bound in \(P\)
coordinates also.

By \eqref{eq:37} the errors are \(O_\xi(s_i^{0.48})\), summable. The same estimate holds from \(i=a\)
uniformly for \(\xi=\Lambda_a z_0\) when the fixed smooth packet \(z_0\) has no colors from \(a\) on,
since its preexisting derivative cost is \(O_{z_0}(1+s_a^{-0.52})\). The telescoping difference in norm
is exactly \(\|(D_i-D_i^{\mathrm{lab}})D_{a:i}\xi\|\). Density proves \eqref{eq:38}. The ranges are
nested by \(\mathcal J_a=\mathcal J_{a+1}D_a\), and their union is dense. In fact their ranges
coincide since \(D_a\) is unitary.

\subsection{Localized marks during the comparison}

The running scale is now \(b=s_j\), \(j\ge a\). Put
\(m=\lfloor5j/4\rfloor\), so \(b^{5/4}\le\rho=s_m<2b^{5/4}\).
We allow depths differing from \(m\) by at most two. Consider
\[
 Z=U_2(P)e^{-itL_m}U_1(P)\xi,\qquad 0\le t\le C T_j ,
 \tag{39}\label{eq:39}
\]
where \(\xi\) satisfies~\eqref{eq:32} and the uniform moment bounds
of Section~\ref{sec:6}. Both \(U_1\) and \(U_2\) are products from
\eqref{eq:37} with \(a\le i\le m+2\), a common fixed multiplicity
bound \(M_{\rm rot}\) per product and real \(|u|\le1\), including
inverse and partial rotations. The free factor may be absent.
Each forward or inverse string in~\eqref{eq:43} and~\eqref{eq:54}
visits an index at most once. The partial rotations in~\eqref{eq:46}--\eqref{eq:47}
and~\eqref{eq:52}--\eqref{eq:53} add a bounded number of factors per
term, as do the one or two changes of depth. Telescoping sums these
terms without accumulating factors in a single product. The same
bound applies to the inverse string in~\eqref{eq:59}.

\paragraph{Localized field bounds.}
For \(s=s_i\le b\) and an interior smooth test \(w\) with bounded
scaled seminorms,
\[
 \|W_S^p a_i(w)Z\|+\|W_S^p a_i^*(w)Z\|\le C_p s^{-0.04}.
 \tag{40}\label{eq:40}
\]
A factor \(k^\nu\) in the test gains \(s^{|\nu|}\).

\paragraph{Propagation of old marks.}
With the free factor present and \(T_{j-1}\le t\le T_j\), if
\(i<j\) and \(U_2\) contains no rotation in color \(i\), then
\[
 \|1_{Y\le 0.12T_j}\mathcal A_i Z\|\le C_N b^N .
 \tag{41}\label{eq:41}
\]
At \(T_j\) this includes \(i=j\) if omitted from \(U_2\). For \(j=a\) and \(i<a\) it holds on \(0\le
t\le T_a\). It persists after multiplying by \(G_j(Q)\) or \(G_{j+1}(Q)\), also with
\((1+H_c^f)^{1/2}\) on that near vector, and with finitely many coefficients of~\eqref{eq:35} at scale
\(b\) or a near coherent vector \(D(-u h_j(Q))\Omega\), \(|u|\le1\).
In rapid estimates we may include fixed powers of the remaining old
occupations and, at a joining step, those of the indicated copies of
the new color. Derivatives here act on the smooth multipliers and
scaled tests. We use neither a total-number moment down to zero
frequency nor a derivative bound on the prepared family.

\paragraph{Proof of the two estimates.}
The exact marked rotation consists of the homogeneous term
\(e^{uB_l(P-k)}\mathcal A_i z\) and, only when \(l=i\), the additional term
\[
 \sum_d r w_{id}(k)
    \int_0^u e^{(u-v)B_i(P-k)} c_{id}(P-K_{\mathrm{rem}}) e^{vB_i(P)}z\,dv .
 \tag{42}\label{eq:42}
\]
This follows by moving the mark through the generator in~\eqref{eq:34} and solving the resulting
equation. It holds also for the inverse rotations with negative \(u\). Marking the free factor gives
\(e^{-it(r+L_m(P-k))}\mathcal A_i z\).

In a product the homogeneous term continues through the next factor at
momentum \(P-k\). A contraction in~\eqref{eq:42} removes the mark.
Consequently the two strings together give one homogeneous term and at
most \(2M_{\rm rot}\) sources, each bounded in the remaining weights by
\eqref{eq:35}--\eqref{eq:36}. A source carries its own scaled bump,
with derivative cost \(s_i^{-l}\) at order \(l\).

Write \(\mathcal H_\alpha\) for the space with norm
\(\|(1+S_{\rm rem})^\alpha\cdot\|\) on the unmarked variables. When we use
the separated multiplier estimate to order \(l\) on each side of the
free evolution, we allow the losses
\[
 \mathcal H_{\alpha+2l}
 \xrightarrow{\,U_1(P-k)\,}\mathcal H_{\alpha+l}
 \xrightarrow{\,e^{-itp(r)}\,}\mathcal H_{\alpha+l}
 \xrightarrow{\,U_2(P-k)\,}\mathcal H_\alpha .
\]
Here \(p(r)\) denotes the scalar energy on the remaining configuration.
The two losses of \(l\) are for derivatives of the multipliers. Reserve
additional fixed weights for any further insertions. The remaining
weights commute with \(Y\) and with the scalar phase. By~\eqref{eq:37}
each order \(l\) costs at most \(C_l b^{-0.66l}\), since
\((5/4)0.52=0.65<0.66\) and changing the depth by two contributes only
a constant. The additional multipliers of~\eqref{eq:41} satisfy the
same bound by~\eqref{eq:10}, \eqref{eq:35} and differentiation of the
coherent vector. Equation~\eqref{eq:10} permits the core form norm
on the ground-vector factor.

Conditionally on the remaining configuration,
\(p(r)=r+E_m(P-rn-K_{\rm rem})+S_{\rm rem}\), with
\(3/4\le p'\le5/4\) and \(\|\partial^l p'\|_\infty\le C_l b^{-0.66l}\).
The additive constant \(S_{\rm rem}\) has no effect on propagation.
Divide the forbidden distance into three fixed positive fractions.
Use the separated estimate for each multiplier and~\eqref{eq:17}
with \(d_1=C b^{-0.66}\) for the intervening evolution.
No derivative falls on \(\xi\).

For~\eqref{eq:40} keep first the part of the initial mark in
\(Y\le4L_s\), controlled by~\eqref{eq:33}. Transfer from its complement
to \(Y\le L_s\) is rapid even at \(t=0\), since
\(d_1\le C s^{-0.66}\) and \(L_s=s^{-1.01}\).
The test beyond \(L_s\) has norm \(O_N((sL_s)^{-N})\), which absorbs
the single-color loss \(s^{-1/2}\) upon increasing \(N\).
Use the direct weighted bounds for the sources. Cauchy--Schwarz gives
the annihilation estimate with loss \(s^{-0.02}\).
For creation, the canonical commutation relations give this bound at
weight zero. Interpolation with the crude \(s^{-1/2}\) bound at weight
\(25p+1\) costs at most \(0.02+(0.5-0.02)/25<0.04\) in the exponent.
Only finitely many scaled seminorms enter, so \(k^\nu\) retains the
factor \(s^{|\nu|}\).

For~\eqref{eq:41}, \(t/2\ge 2^{-1-9/8}T_j>0.22T_j\).
The initial part below \(-0.03T_j\) is rapidly small by~\eqref{eq:32}.
For \(a\le i\le j\) this uses \(s_i\ge b\) and
\(T_j/L_{s_i}\ge b^{-9/8+1.01}\to\infty\). For \(i<a\) use the
extracted-color estimate there. Since \(U_2\) omits \(i\), every
source of this color occurs before the free evolution. Its derivatives
cost at most \(C_l b^{-l}\), giving the same rapid left tail.
The margin \(0.22-0.03-0.12=0.07\) leaves room for both multipliers
and the free propagation. This includes \(i=j\) at \(T_j\) under the
same omission. For \(j=a,\ i<a\) there is no old source on either
side. The initial separation in~\eqref{eq:32} then suffices throughout
\(0\le t\le T_a\), including time zero. At a change of radius the
inequality \(0.04\,2^{9/8}<0.12\) preserves the separation.

\paragraph{Occupation weights.}
Let \(N_r\) count the remaining slots in the indicated old colors or
in the copies of the joining color, and let \(P_Y\) be the marked
projection. These operators commute. For a fixed nonnegative integer \(k\),
\[
 \|(1+N_r)^kP_Y w\|^2
 \le \|P_Y w\|\,\|(1+N_r)^{2k}w\| .
\]
Include the core half-weight first by~\eqref{eq:10}. Each old slot and
each slot in color \(j\) has energy at least \(b/2\). Thus the counts
cost at most \(2/b\) times the corresponding soft energies. Together
with the bounded moments of the conditional coherent vector,
\eqref{eq:9} and~\eqref{eq:36} bound the second factor by a polynomial
in \(b^{-1}\). Section~\ref{sec:9} applies this estimate to the two inputs.
Increasing the order in the first factor absorbs this polynomial and
the sum over \(O(1+j)\) old colors.

\section{Recoil and the cancellation on one interval}\label{sec:8}

On the target of \(G_j\) let \(H^{[j]}\) consist of \(H_j(Q)+S\) and the fields \(\Phi_i\) on radiation
for \(i\ge j\). The old radiation colors \(i<j\) are free apart from the momentum subtraction in \(Q\).
Set
\[
 Z_m(t)=D_{j:m}^* e^{-itL_m} D_{a:m}\xi,\qquad X_j(t)=G_j Z_m(t).
\]
We show
\[
 \|(H^{[j]}-i\partial_t)X_j(t)\|\le C b^{1.20},\qquad 0\le t\le T_j .
 \tag{43}\label{eq:43}
\]

The cross term with the core merits care. In the commutator of \(H_j(P-K)\) with an added creation at
\(k\), the form difference evaluated before creation is exactly
\[
 H_j(Q-k)-H_j(Q)=-k\cdot V_j(Q)+r^2/2.
 \tag{44}\label{eq:44}
\]
For annihilation the reversed shift gives the corresponding adjoint commutator with opposite sign. In
particular the UV term of the first difference is \(k\cdot(A+A^*)\), bounded by \(C|\lambda|r\) between
the form space and its dual. Only the recoil depends on the soft variables. Differentiating the weak
eigenvalue equation yields, in the form dual,
\[
 (H_j-E_j)\partial_l\varphi_j=-(V_{j,l}-v_{j,l})\varphi_j .
\]
Here is the forced-radiation derivative correction in the scalar model. Freeze the hard
momentum at \(w\) for this calculation, and write \(b_l^{\mathrm{rec}}=(Q-w)_l\) on a radiation
configuration. For a creation the increment of \(Q\) is \(-k\). The linear terms from inserting
\[
 \varphi_j(w)z+\sum_l(\partial_l\varphi_j)(w)b_l^{\mathrm{rec}}z
\]
in \(H_j(Q)-E_j(Q)\) are
\[
 \sum_l\big[(V_{j,l}-v_{j,l})\varphi_j+
            (H_j-E_j)\partial_l\varphi_j\big]\!(w)b_l^{\mathrm{rec}}z=0
\]
in the form dual by~\eqref{eq:10d}. The superscript distinguishes this increment from the radial source
in~\eqref{eq:13}. No vector potential appears in the increment for a scalar linear coupling.
At fixed total momentum the components commute, so we can retain the entire function
\(\varphi_j(w+b^{\mathrm{rec}})\) including the derivative correction. This avoids a Taylor
error on configurations containing many previously emitted particles. To
make the ordering precise, let \(\iota_j(Q)\) send a scalar \(z\) to \(\varphi_j(Q)z\) on the ball of
definition, and set it to zero outside. The scalar factor \(\gamma(Q)\) acts on the right of this
insertion map, on the radiation input,
\[
 G_j=\iota_j(Q)\gamma(Q),\qquad
 X_j(t)=\iota_j(Q)\bigl[\gamma(Q)Z_m(t)\bigr],\qquad Q=P-K .
\]
Here \(K\) includes the entire radiation configuration, even the unsplit tail.
The identity \(H_j(Q)G_j(Q)=E_j(Q)G_j(Q)\) holds pointwise on that configuration. This identity places
\(X_j\) in the operator domain of \(H^{[j]}\) by~\eqref{eq:6}, \eqref{eq:36}. After applying it, the
only hard-vector error is the field difference \(\sum_{i\ge j}(\Phi_iG_j-G_j\Phi_i)\). It is an
ordinary Hilbert-space vector. There is no use of \(A^*\varphi_j\) as a Hilbert-space vector.

With \(Q\) now the output momentum, the creation and deletion differences are \(G_j(Q+k)-G_j(Q)\) and
\(G_j(Q-k)-G_j(Q)\), respectively. For instance the creation difference is
\[
 \varphi_j(Q+k)\gamma(Q+k)-\varphi_j(Q)\gamma(Q).
\]
Each product uses its own momentum argument before the zero extension. Freezing the cutoff at the
output would omit its finite difference. Taylor expand through order eleven. For \(s=s_i\le b\) each
order \(1\le l<12\) costs \(C_l b^{-\beta l}s^{1+l-0.04}\) by~\eqref{eq:10}, \eqref{eq:40}, and the
remainder costs \(C b^{-12\beta}s^{13-1/2}\). For the latter take the supremum of the vector kernel after
factoring the scalar test envelope and use the unlocalized bound
\(N_i\le 2S/s_i\) for this single color. This
works for vector-valued creation by the triangle inequality in the slot sum and for annihilation by
Cauchy--Schwarz. Summation gives \(O(b^{1.455})\).

\subsection{Ordered commutators and the scalar cancellation}

For \(j\le i<m,\ s=s_i,\ I=I_i^e(Q)\), the ordered commutators on the intermediate states \eqref{eq:39}
satisfy
\[
 \begin{aligned}
 \bigl[B_i,L_i\bigr]&=-\Phi_i+\mathcal E_1,&
 \|\mathcal E_1 Z\|&\le C s^{3/2-\tau},\\
 \bigl[B_i,\textstyle\sum_{l\ge i}\Phi_l\bigr]&=-2I+\mathcal E_2,&
 \|\mathcal E_2 Z\|&\le C s^{3/2-\tau-0.04},\\
 &&\|[B_i,I]Z\|&\le C s^{3/2-\tau}.
 \end{aligned}
 \tag{45}\label{eq:45}
\]
For the first identity, \(r+E_i(Q-k)-E_i(Q)=r-k\cdot v_i(Q)+O(s^{2-\tau})\), where \(Q\) is before
creation. Multiplying by \(h_i\) gives \(g_i\) in the leading term. The adjoint gives deletion, and the
error costs at most the factor \(s^{-1/2}\) in occupation. The last bound follows from \(|\partial
I|\le C s^{1-\tau}\).

In the middle identity the two scalar contractions give \(-2\sum_d\langle w_{id},g_i\rangle
c_{id}=-2I\). The remaining terms are
\[
 a_i^*(w_{id})[c_{id},\Phi_l]-[c_{id},\Phi_l]a_i(w_{id}).
\]
Taylor expand each coefficient difference at the output of its commutator. For \(u=s_l\le s\) the order
\(k\ge1\) before the twelfth remainder costs
\[
 C_k s^{-1/2-\tau-(k-1)\beta}\,u^{1+k-0.04}.
\]
For the first product use \(N_i\le 2S/s\) on the outside field and
\eqref{eq:40} with a weight on the inner field. For the second, commute
the scalar test field in the Taylor term through the annihilator before
taking the same number bound, leaving the coefficient on the left.
The equal-color scalar contraction costs \(C_k u^{1+k}\) before the
coefficient estimate. The twelfth remainder uses two single-color
factors, at \(s\) and \(u\) respectively, and costs
\(C s^{-1/2-\tau-11\beta}u^{13-1/2}\). All are summable in
\(d,l\) by~\eqref{eq:35} and geometric summation. This proves \eqref{eq:45}, also with bounded scalar
multiples of the fields and the corresponding multiple on the contraction.

Preserve the order of the factors when differentiating, for \(0\le u\le1\),
\[
 e^{-uB_i}\{M_i-u\Phi_i-(2u-u^2)I\}e^{uB_i}.
 \tag{46}\label{eq:46}
\]
Inside the conjugation the derivative is the explicit derivative minus the commutator with \(B_i\).
Equation~\eqref{eq:45} cancels both the field and the scalar terms. Integrate on \(D_i^*Z\), so the
error terms act on \(e^{(u-1)B_i}Z\). The endpoint comparison with \(M_{i+1}\) uses \eqref{eq:11}. Thus
\(M_i D_i^*-D_i^*M_{i+1}\) gives \(O(s^{1.45})\) plus \(D_i^*\) times a multiplier \(O(s)\) supported
on \(|Q|>0.073\mu\).

All formulas follow on vectors with all soft moments by~\eqref{eq:36} and the field bounds, first on
generator domains with finitely many commuted weights. Truncating the number and then passing on higher
weights gives the same identities.

Use the exact telescoping
\[
 \begin{aligned}
 &M_jD_{j:m}^*-D_{j:m}^*L_m\\
 &\quad=\sum_{i=j}^{m-1}D_{j:i}^*(M_iD_i^*-D_i^*M_{i+1})D_{i+1:m}^*
   +D_{j:m}^*(M_m-L_m).
 \end{aligned}
\]
On \(e^{-itL_m}D_{a:m}\xi\) all inner errors have the order of factors in~\eqref{eq:39}. The
exceptional multiplier contributes at most \(C s\sqrt b\) after left multiplication by \(G_j\), since
\[
 \|[\gamma(Q),D_l^{\pm1}]z\|\le C\sqrt{s_l}\|W_S z\|
 \tag{47}\label{eq:47}
\]
by Duhamel, the coefficient difference \(O(s_l)\), and \eqref{eq:36}. In detail, denote the exceptional
multiplier by \(e_i(Q)\). Its term has the order
\[
 \begin{aligned}
 G_jD_{j:i}^*D_i^*e_i(Q)
  &=\iota_j(Q)\gamma(Q)D_{j:i+1}^*e_i(Q)\\
  &=\iota_j(Q)[\gamma(Q),D_{j:i+1}^*]e_i(Q).
 \end{aligned}
\]
The second equality moves the scalar factor to the right through the inverse rotations. The term with
\(\gamma(Q)\) adjacent to \(e_i(Q)\) vanishes, since \(\gamma\) is supported in \(|Q|<0.070\mu\) and
\(e_i\) vanishes for \(|Q|\le 0.073\mu\).
By \eqref{eq:47} and \eqref{eq:36} the commutator costs \(C\sum_{l=j}^{i}\sqrt{s_l}\le C'\sqrt b\) from
one soft weight to the Hilbert norm. The exceptional multiplier itself is \(O(s)\) in every weight. The
final tail in \(M_m-L_m\) is bounded by \(C\rho^{0.96}\) by~\eqref{eq:40}, even though no finite
rotation acts below the depth. Since \(\rho^{0.96}\le C b^{1.20}\), this proves \eqref{eq:43}.

\paragraph{Changing the depth.}
A change of depth from \(m\) to \(m+1\) costs at most \(C
T_j\rho^{0.96}\) in the reconstructed vector for \(0\le t\le T_j\). Indeed compare \(D_m^*e^{-it
L_{m+1}}D_m\) with \(e^{-itL_m}\) on \(D_{a:m}\xi\). Duhamel integrates \(L_mD_m^*-D_m^*L_{m+1}\)
acting on \(e^{-ivL_{m+1}}D_{a:m+1}\xi\). Apply \eqref{eq:45}--\eqref{eq:46} just for \(\Phi_m\),
retaining an extra term of size \(C\rho^{0.96}\) from that field and using the global \(O(\rho)\)
energy error. All outer factors have norm at most one. This works also for the next lower inverse index
\(j+1\), and for two successive changes of depth.

\section{Recombination in form norm}\label{sec:9}

Take a smooth angle \(\theta\) zero through \(0.01\) and \(\pi/2\) from \(0.03\) onwards, with values in
\([0,\pi/2]\). On each color \(i<j\) use the row
\[
 J_T(f_{\mathrm{near}},f_{\mathrm{rad}})=
 \mathfrak e_i^*\big(\cos\theta(Y/T) \mathfrak e_i f_{\mathrm{near}}
              +\sin\theta(Y/T) \mathfrak e_i f_{\mathrm{rad}}\big).
 \tag{48}\label{eq:48}
\]
It is a contraction since the uncompressed row times its adjoint is one. Let \(R_{j,T}\) be its second
quantization on these colors, the identity elsewhere including the core, and write \(R_j=R_{j,T_j}\).
Everything acts at fixed total \(P\).

The marks of \(X_j(t)\) are separated on the applicable intervals in~\eqref{eq:41}. Namely near marks
at \(Y\ge 0.009T_j\) and old radiation marks at \(Y\le 0.04T_j\) have norms \(O_N(b^N)\), including
with \((1+H_c^f)^{1/2}\). For near marks this follows from~\eqref{eq:15} and \(s_iT_j\ge b^{-1/8}\),
and for radiation marks from~\eqref{eq:41}. The bounds hold also across the change to \(T_{j+1}\) at
\(T_j\), since \(0.04\,2^{9/8}<0.12\).

For \(i<j\) the old occupation of the two inputs satisfies
\(N_{\rm old}\le C(S_{\rm near}+S)/b\).
Equations~\eqref{eq:9} and~\eqref{eq:36} give every fixed moment
with this polynomial loss, also with the indicated core weight.
For a marked slot count the remaining occupation plus one and use
the interpolation following~\eqref{eq:42}. At the joining step
\(N_{j,\rm rad}\le2S/b\). Conditional on the radiation configuration,
the new near vector is coherent with amplitude \(-u h_j(Q)\), of
uniformly bounded norm for \(|u|\le1\). Its number moments of each
fixed order are therefore uniformly bounded. These are the only
additional counts needed for the new color.

We next use this separation to estimate the action of the row on norms, quadratic forms and functions of the residual momentum.

\subsection{Norm preservation}

On these vectors \(R_j\) preserves the norm up to \(O_N(b^N)\). Use \(1-\Gamma(J^*J)\le
d\Gamma(1-J^*J)\). For a single near input \(f\), the loss of squared norm through the restricted
cosine is at most \(2\|f\|\|(1-\cos\theta(Y/T))\mathfrak e_i f\|\). The sine gives the analogous
radiation estimate. Apply the triangle inequality for \((1-J^*J)^{1/2}\) to the two components of the
mark.

Also changing a row on a vector whose marks miss the region of change costs a rapid norm error. On each
\(n\)-sector telescope the tensor products of contractions. The resulting bound is at most \(\sqrt n\)
times the norm of the row difference on the marked vector with the usual \(\sqrt n\) mark
normalization.

\subsection{Recombination in the form dual}

With \(\mathcal Q\) the physical enlarged form space with norm \(\|(H-E_*+2)^{1/2}\cdot\|\),
\[
 \|R_j X_j(t)\|_{\mathcal Q}\le C,\qquad
 \|(H R_j-R_j H^{[j]})X_j(t)\|_{\mathcal Q^*}\le C_N b^N .
 \tag{49}\label{eq:49}
\]
We prove this estimate explicitly. For total soft energy or a component of soft momentum on both sides
of \(R_j\), a one-slot difference through \(J_T\) is \(O(1/T)\) times a transition derivative before
restriction, with bounded angular coefficients, since \(r,k_l=r n_l\) commute with the interval
restrictions. The double difference is a second derivative times \(O(1/T^2)\). On a sector the sums of
single and double differences have at most \(n+n^2\) terms. In each term at least one marked slot is on
the transition. With the preceding number bounds they are rapidly small on \(X_j\), including with
\((1+H_c^f)^{1/2}\).

Write \(R=R_j\) in this paragraph and \(V^0_{\mathrm{out}},V^0_{\mathrm{in}}\) for a component of the
free kinetic momentum \(P-P_c-K_{\mathrm{all\ soft}}\) on the output and input, counting both soft
copies there. Put
\[
 D_1=V^0_{\mathrm{out}} R-R V^0_{\mathrm{in}},\qquad
 D_2=V^0_{\mathrm{out}}D_1-D_1 V^0_{\mathrm{in}}.
\]
These are precisely soft differences since all other terms commute. We have
\[
 \begin{aligned}
 \tfrac12\big((V^0_{\mathrm{out}})^2R-R(V^0_{\mathrm{in}})^2\big)
       &=V^0_{\mathrm{out}}D_1-\tfrac12 D_2,\\
 \delta_R(-A_l^*V^0-V^0 A_l)&=-A_l^*D_1-D_1 A_l ,
 \end{aligned}
 \tag{50}\label{eq:50}
\]
where \(\delta_R C=C_{\mathrm{out}}R-R C_{\mathrm{in}}\). Test the first right side against a form unit
vector, placing \(V^0_{\mathrm{out}}\) on that test. For the second, place \(A_l\) on the test in the
first term and use \(D_1 A_l X_j=A_l D_1 X_j\) in the second. Both are rapid by the core-weighted
difference bound and the annihilator estimate of Section~\ref{sec:2}.

All core-only terms, in particular the pair forms, commute through \(R\) exactly. This is why the UV
part can stay in one unsplit factor.

For the old linear fields use
\(\Gamma(J)a^*(h)=a^*(Jh)\Gamma(J)\) and \(a(h)\Gamma(J)=\Gamma(J)a(J^*h)\).
The two differences of \(g_i\) through the row and its adjoint have norms bounded by \(C_N s_i(s_i
T_j)^{-N}\) by scaled smoothness on the line. Old occupation costs polynomial factors. All unsplit
fields commute. In particular, writing \(D_S=S_{\mathrm{out}}R-RS_{\mathrm{in}}\) for the soft energy
difference, the dual error on \(X_j\) is bounded by a fixed constant times
\[
 \|D_S X_j\|+\sum_l
 \left(\|(1+H_c^f)^{1/2}D_{1,l}X_j\|+\|D_{2,l}X_j\|\right)
 + C_N b^N .
\]
The component index \(l\) is restored here. Every norm on the right involves an ordinary Hilbert vector.

Finally \(X_j\) has bounded input form norm by~\eqref{eq:5}, \eqref{eq:9} and the ground equation at
\(Q\) on \(\operatorname{supp}\gamma\). The first kinetic difference gives a uniform output kinetic
bound, the energy difference controls output soft energy using the input soft moments, and the core
free form norm passes through the contraction. This proves both bounds in~\eqref{eq:49}.

For domain justification one may first test on finite sectors of bounded momenta. There \(R^*\) takes
tests into the input form domain, and \eqref{eq:50} is a form calculation by approximation of the core
kernels. Truncation of soft occupation and approximation in the free form space with the soft weights
used above justify the identities on \(X_j\). The resulting linear functionals are bounded in the
output form norm and extend by density. No claim that \(R_j\) maps the whole operator domain into the
operator domain is needed.

\subsection{\texorpdfstring{F\kern0.04em u}{Fu}nctions of the residual momentum}

Let \(R=\Gamma(J_{T_{j+1}})\) act on the joining color \(j\) alone.
Before the row, \(Q=P-K\) subtracts the radiation momentum.
Put \(Q_b=Q-K_{\rm new,near}\) to count both copies of color \(j\).
After the row, \(Q_o\) subtracts the radiation momentum including
the joined color. Neither \(Q_b\) nor \(Q_o\) subtracts any earlier
near momentum. On the separated vectors below,
\[
 (c(Q_o)R-Rc(Q_b))X=O_N(b^N)
 \tag{51}\label{eq:51}
\]
for the coefficients of~\eqref{eq:34} at scale \(b\), summed with
their test seminorms. We allow fixed polynomial weights in the old
counts and in the two copies of color \(j\) just estimated, using
the combined count after the row. First take \(c\) compactly supported
in a fixed set. Its derivatives through order \(l\) cost at most
\(C_l b^{-\beta l}\) by~\eqref{eq:35}. In Fourier inversion use Duhamel for
\(e^{iz\cdot Q_o}R-R e^{iz\cdot Q_b}\) on \(|z|\le b^{-0.8}\). The input phases translate each marked
\(Y\) by at most \(|z|\), within the separation margins. The one-slot momentum difference is therefore
rapid uniformly on this region. The Fourier \(L^1\) cost is polynomial. The integral beyond
\(b^{-0.8}\) is rapid by integration by parts since \(0.8>\beta\).

In the application \(Q\) is in a fixed compact set and \(Q_b=Q-K_{\mathrm{new,near}}\) with
\(|K_{\mathrm{new,near}}|\le2b N_{\mathrm{new,near}}\) in a coherent state having all number moments
bounded. Hence the input lies in a larger fixed ball up to rapid errors. The compact version applied to
a cutoff one on that ball localizes the output as well. This proves \eqref{eq:51} for the original
coefficients. The argument persists with a scalar obtained by annihilating one of the near coherent
tests, by~\eqref{eq:35}.

\section{Changing the shell and taking the limit}\label{sec:10}

At \(t=T_j\) use the old depth and put \(Y_0=D_{j+1:m}^* e^{-itL_m}D_{a:m}\xi\). We prove
\[
 \|R_j G_j D_j^*Y_0-R_{j+1}G_{j+1}Y_0\|\le C b^{0.45}.
 \tag{52}\label{eq:52}
\]
Change the old rows on the left to radius \(T_{j+1}\), with rapid error by~\eqref{eq:41},
\eqref{eq:48}. Keep those rows outside the remaining comparison. On the right replace \(G_{j+1}\) by
\(X_1\) from
\[
 X_u(Q)=\bigl(\varphi_j(Q)\otimes D(-u h_j(Q))\Omega\bigr)\gamma(Q),\qquad 0\le u\le1 .
\]
This costs \(O(b^{1/2})\) by~\eqref{eq:11}. Again the scalar \(\gamma(Q)\) acts on the radiation
input on the right. Here \(Q\) omits the new near copy from the subtraction. For its single row \(R\)
of~\eqref{eq:51} we have
\[
 \|\partial_u(R X_u Y_0)+B_j R X_u Y_0\|\le C b^{0.49}.
 \tag{53}\label{eq:53}
\]
In fact the derivative inserts the negative ordinary near generator at \(Q\). In the output creation
term of~\eqref{eq:34} move \(c_{jd}(Q_o)\) through the row by~\eqref{eq:51}, then replace \(Q_b\) by
\(Q\). By~\eqref{eq:35} and the bound on \(K_{\rm new,near}\) the
coefficient difference costs \(C b^{1-\tau}N_{\rm new,near}\).
Creation supplies a further square root of the joined count plus one.
Conditioning on the radiation configuration and using the uniform
near moments and \(N_{j,\rm rad}\le2S/b\) gives
\[
 \|N_{\rm new,near}(1+N_{\rm new,near}+N_{j,\rm rad})^{1/2}X_u Y_0\|
 \le C b^{-1/2}.
\]
Thus the cost is \(C b^{1-\tau-1/2}=C b^{0.49}\).
Pull the creation onto the near slot with rapid test error by~\eqref{eq:48}.

For annihilation first pull the test onto that slot by the adjoint row. Its near annihilation gives the
scalar \(-u\langle w_{jd},h_j(Q)\rangle\) on the coherent vector. Use \eqref{eq:51} on this input and
the same coefficient replacement. The two resulting terms cancel the differentiated near generator.
This proves \eqref{eq:53}.

At \(u=0\) the row on the vacuum and outgoing slot differs from identification by a rapid error by
\eqref{eq:41}. Integrating after multiplication by \(e^{uB_j}\) thus compares \(R X_1Y_0\) to
\(D_j^*G_jY_0\).

To interchange \(D_j^*\) and \(G_j\) use Duhamel and expand the coefficient differences as in
\eqref{eq:43}, now with test norm \(O(1)\). In creation ordering also Taylor expand the pre-creation
coefficient about the output momentum. By \eqref{eq:10}, \eqref{eq:35}, \eqref{eq:40} the first order
is \(O(b^{1-\beta-0.04})\), higher orders improve by \(b^{1-\beta}\) each, and the twelfth remainder
costs \(C b^{12(1-\beta)-1/2}\). The extra partial rotation is allowed in~\eqref{eq:39}. Since
\(1-\beta-0.04=0.455>0.45\), this proves \eqref{eq:52}.
Here the localization in~\eqref{eq:40} is essential. The single-color
bound alone would give \(1-\beta-1/2=-0.005\).

\subsection{Strong convergence and a uniform estimate}

Define contractions from the soft comparison space over all \(q\) by
\[
 W_t=e^{itH} R_j G_j D_{j:m}^* e^{-itL_m}\Lambda_m ,
 \qquad T_{j-1}\le t\le T_j,\qquad m=\lfloor 5j/4\rfloor .
 \tag{54}\label{eq:54}
\]
At a common endpoint use the interval ending there. We estimate the jump to the next interval separately.
On \(\mathcal J_a\xi\) replace \(\Lambda_m\mathcal J_a\xi\) by \(D_{a:m}\xi\), with norm error tending
to zero by~\eqref{eq:38}. This replacement need only converge at the two endpoints being compared. The
substituted expression is \(e^{itH}R_j X_j(t)\).

On every interval where we can apply
\eqref{eq:41}, the difference of two values of the substituted expression has norm in \(\mathcal Q^*\)
at most
\[
 C T_j (b^{1.20}+C_N b^N)\le C' b^{3/40}
\]
by~\eqref{eq:43}, \eqref{eq:49}. To see this, differentiate in pairings with evolved form tests, first in a
bounded spectral subspace of \(H\), and integrate. The form norm is invariant under the evolution. For
example if \(Y(t)=R_j X_j(t)\), the absolute difference of the pairings of \(e^{itH}Y(t)\) at two
endpoints with a test \(\eta\) is bounded by
\[
 \int \|\eta\|_{\mathcal Q}\left(
 \|(HR_j-R_jH^{[j]})X_j(v)\|_{\mathcal Q^*}
 +\|(H^{[j]}-i\partial_v)X_j(v)\|\right)\,dv
\]
over their interval. The endpoints have uniformly bounded \(\mathcal Q\) norm by~\eqref{eq:49}. The
inequality \(\|w\|^2\le\|w\|_{\mathcal Q}\|w\|_{\mathcal Q^*}\) gives a Hilbert-space bound \(C
b^{3/80}\).

At a change of interval \eqref{eq:52} and the depth bound of Section~\ref{sec:8} add
\(C(b^{0.45}+b^{3/40})\). All these dyadic series converge. The powers of \(b=s_j\)
in the comparison can be read off from the following estimates.

\begin{center}
\small
\renewcommand{\arraystretch}{1.15}
\setlength{\tabcolsep}{5pt}
\begin{tabularx}{\linewidth}{@{}Yll@{}}
\toprule
\textbf{Contribution} & \textbf{Estimate} & \textbf{Bound} \\
\midrule
Hard vector change & \eqref{eq:11} & \(O(b^{1/2})\) \\
\addlinespace[2pt]
Field difference on the hard vector & \eqref{eq:10}, \eqref{eq:40} & \(O(b^{1.455})\) \\
\addlinespace[2pt]
Mixed field errors & \eqref{eq:45}--\eqref{eq:46} & \(O(b^{1.45})\) \\
\addlinespace[2pt]
Field below rotation depth & \(\rho^{0.96}\) & \(O(b^{1.20})\) \\
\addlinespace[2pt]
Integrated error in the form dual & \eqref{eq:43}, \eqref{eq:49} & \(O(b^{3/40})\) \\
\addlinespace[2pt]
Endpoint difference in Hilbert norm & Form interpolation & \(O(b^{3/80})\) \\
\addlinespace[2pt]
Change of the old colors & \eqref{eq:52} & \(O(b^{0.45})\) \\
\bottomrule
\end{tabularx}
\end{center}

We first take smooth finite packets at fixed \(a\).
The density in~\eqref{eq:38} and contractivity then give a strong limit \(W_\infty\) in~\eqref{eq:54}. The norm of the substituted expression differs from
\(\|\gamma(Q)Z_m(t)\|\) by a rapid error. By \eqref{eq:47} commuting through the left inverse rotations
costs \(O(\sqrt b)\). The remaining norm is \(\|\gamma(q)\Lambda_m^*D_{a:m}\xi\|\) since the ordinary
shifts preserve \(q\). Density and polarization give
\[
 W_\infty^* W_\infty=\gamma(q)^2 .
 \tag{55}\label{eq:55}
\]

\paragraph{Uniform comparison of prepared packets.}
Let \(\xi_a\) satisfy~\eqref{eq:32}--\eqref{eq:33} and
\(\sup_a\|(1+S)^p\xi_a\|<\infty\) for each fixed \(p\), with uniform
constants. This includes~\eqref{eq:31} for any admissible choice of
\(t_0(a)\). With \(C\) independent of \(a\) and \(t_0(a)\), we claim
\[
 \|R_a G_a\xi_a-W_\infty\mathcal J_a\xi_a\|\le C s_a^{3/80}.
 \tag{56}\label{eq:56}
\]
Start the substituted evolution at \(j=a,t=0\). The two strings
\(D_{a:m}^*D_{a:m}\) cancel, and~\eqref{eq:41} applies on the whole
first interval. Sum the interval errors and jumps through a finite
terminal time. Their sum is bounded by
\(C\sum_{j\ge a}(s_j^{3/80}+s_j^{0.45}+s_j^{3/40})\le C' s_a^{3/80}\).
Only now let the terminal time tend to infinity at fixed \(a\).
Equation~\eqref{eq:38} is used at the outer endpoint to recover
\(W_\infty\mathcal J_a\xi_a\). There is no sum of errors from that
strong limit. This proves~\eqref{eq:56} without a uniform rate
in~\eqref{eq:38} or a \(P\)-derivative of \(\xi_a\).

\section{Intertwining and surjectivity at low energy}\label{sec:11}

The comparison translations for \eqref{eq:54} are
\[
 U^x(u,y)=\operatorname*{s-lim}_{m\to\infty}
        \Lambda_m^* e^{iuL_m-iy\cdot P}\Lambda_m .
\]
These are \eqref{eq:2} with \(E^x\) and the step profile \(f^{\mathrm{st}}_i(q)=h_i(q)\) in the soft
colors. The limit follows from~\eqref{eq:10} and \(\sum_{i\ge m}\|\sqrt r\,h_i\|^2=O(s_m)\) by the
cocycle argument in Section~\ref{sec:1}. The factors before \(\Lambda_m\) in~\eqref{eq:54} preserve
total momentum. Compare \(t,t+u\) along times in the same interval, possible for every fixed \(u\). The
formula \eqref{eq:54} then gives
\[
 T^c(u,y)W_\infty=W_\infty U^x(u,y).
 \tag{57}\label{eq:57}
\]
In particular the closure of the range reduces the translations.

We next show that this closure contains \(\mathcal L^c\). In \eqref{eq:31} using~\eqref{eq:30a} the
prepared packet has norm tending to one, and
\[
 \operatorname{Re}\langle z_a,(J_R^h)^* G_a\xi_a\rangle\longrightarrow1
\]
by~\eqref{eq:30} and the small insertion error. In fact for \(y=G_a^*J_R^h z_a\) the inner product
equals \(\langle y,P_{\mathrm{int}}y\rangle\ge\|\xi_a\|^2\). Both vectors have norm at most one.

To change the adjoint row at radius \(R\) into \(R_a\), write \(X=G_a\xi_a\), and temporarily let the
inputs to \eqref{eq:48} be on the whole radial line, keeping the output restriction. Denote that
contraction by \(R_a^{\mathrm{line}}\), with zero extensions understood. On the old colors set
\(A=\Gamma(1_{\mathrm{near}}\oplus \sin\theta_0(Y/R))\) on the line. Then
\[
 (J_R^h)^* X=R_a^{\mathrm{line}} A X+o(1).
\]
The radiation entries agree since \(\sin\theta(Y/T_a)\sin\theta_0(Y/R)=\sin\theta_0(Y/R)\). The
difference of the near entries on the near marks is rapidly small by~\eqref{eq:15} and sector
telescoping. The operator \(A\) is a positive contraction, so \(\|AX\|\to1\) implies
\(\|(1-A)X\|^2\le\|X\|^2-\|AX\|^2\to0\). This argument allows entanglement between the two sets of
slots.

Hence \(\|z_a-R_aG_a\xi_a\|\to0\). Write
\(\mathcal R=\overline{\operatorname{Ran}W_\infty}\).
Since \(\mathcal R\) reduces the translations by~\eqref{eq:57},
\[
 \operatorname{dist}(\psi,\mathcal R)
 =\operatorname{dist}(e^{-it_0(a)H}\psi,\mathcal R)
 \le\|z_a-R_aG_a\xi_a\|+C s_a^{3/80}
\]
by~\eqref{eq:56}. Let \(a\to\infty\). The starting packets are dense,
so \(\mathcal L^c\subset\mathcal R\).

\subsection{Laboratory fields}

For any smooth test \(h\) supported in the interiors of finitely many soft colors, we prove, on the
whole comparison space,
\[
 \lim_{t\to\infty}e^{itH}W_{\mathrm{lab}}(e^{-itr}h)e^{-itH}W_\infty z
      = W_\infty\pi_{f^{\mathrm{st}}}(h)z .
 \tag{58}\label{eq:58}
\]
Use \eqref{eq:54} on the two fixed inputs. Before the row, a laboratory creation in the old radiation
shifts \(P\) and \(K\) together. It intertwines through \(G_j\) and commutes with the inverse rotations
on \(i\ge j\). Through the free evolution it loses the phase \(e^{-itr}\), and through \(\Lambda_m\) it
gains the stated coherent Weyl phase. It remains to justify the laboratory Weyl through the row, which
was defined at fixed \(P\).

Put \(X_t=G_j D_{j:m}^* e^{-itL_m}\Lambda_m z\). Then
\[
 \|1_{|x|>0.45t}X_t\|\longrightarrow0,\qquad x=i\nabla_P .
 \tag{59}\label{eq:59}
\]
Indeed for smooth finite packets compute the characteristic function of \(x/t\) by shifting \(P\) by
\(-u/t\). The derivative costs for \(G_j\), the inverse rotations and \(\Lambda_m z\) are at most \(C_z
b^{-0.66}\) on the appropriate weighted spaces by~\eqref{eq:10}, \eqref{eq:36}, \eqref{eq:37}. Divided
by \(t\) they tend to zero. The free phase ratio is \(e^{iu\cdot v_m(Q)}\) up to
\(O(|u|^2\rho^{-\tau}/t)\) by~\eqref{eq:10}.

In the inner product the two ground factors give \(\gamma^2\), which moves through the inverse
rotations by~\eqref{eq:47} at cost \(O(\sqrt b)\). Thus at each fixed \(u\) the result differs by
\(o(1)\) from the characteristic function of the positive configuration measure \(\gamma^2|\Lambda_m
z|^2\) pushed forward by \(v_m\). These measures are supported in \(|v|\le1/4\) and their masses
approximate \(\|X_t\|^2\). Fourier inversion against a smooth cutoff equal to one on that ball and
supported inside \(|v|<0.45\), then density, gives~\eqref{eq:59}.

In particle position the relative test is \(h(k)e^{-itr+ik\cdot x}\). For \(|x|\le 0.45t\) it lies in
\(Y\ge 0.55t\) up to the translated Fourier tail of the fixed smooth bump. In particular both the row
applied to this radiation test and its adjoint applied to the output test differ from the desired tests
by \(O_N(t^{-N})\), since \(0.03 T_j<0.55t\) with a fixed margin.

Use the creation and annihilation formulas following \eqref{eq:50} and integrate in the Weyl parameter.
The error is bounded by the one-particle errors times a constant times
\(1+\|(1+N_{\mathrm{old}})^{1/2}X_t\|\), polynomial in \(b^{-1}\) on smooth packets by~\eqref{eq:9},
\eqref{eq:36}. The same bound holds through the intermediate displacement by the ordinary Weyl shift
formula. The complementary position region costs at most twice its vector norm because the row is
independent of \(P\). Equations~\eqref{eq:59} and \eqref{eq:55} now give \eqref{eq:58} by density.

\subsection{\texorpdfstring{F\kern0.04em r}{Fr}om the step profile to the prescribed profile}

Set \(f^x_i(q)=u_i\zeta g/(r-k\cdot v^x(q))\) in the soft colors. The difference
\(d_f=f^x-f^{\mathrm{st}}\) is uniformly square integrable, by the finite upper colors and the
\(O(s_i^{1-\beta})\) shell norm of the velocity correction in~\eqref{eq:10}. Precompose \(W_\infty\)
with the ordinary decomposable \(D(d_f(q))\) and call the result \(W^x\). The sign is fixed by
\(D(d_f)^*a D(d_f)=a+d_f\). By truncation in~\eqref{eq:2}, \eqref{eq:57} and \eqref{eq:58} now hold
with the profile \(f^x\), and \eqref{eq:55} is unchanged.

The role of the compact function \(\zeta\) is confined to the choice of comparison coordinates.
Two compact profiles agreeing near zero differ by a square-integrable displacement at each \(q\).
At nonzero coupling, extending \(g/(r-k\cdot v)\) to arbitrarily
large \(r\) would add a logarithmic divergence to its squared norm.

The comparison energy is at least \(E^x(q)\). On \(\operatorname{supp}\gamma\), \(E^x=E=E^c\), so the
low part of the range comes entirely from \(q\in\mathcal O\), where \(\gamma=1\). Restrict \(W^x\) to
these \(q\) to obtain an isometry \(W^s\) on the soft comparison space. Apply the physical low spectral
projection to the approximating range vectors constructed above and use~\eqref{eq:57}. The low image is
closed by isometry. This proves \eqref{eq:3} for the enlarged system with soft comparison only,
including equality by the reverse spectral inclusion.

The low comparison subspace generates its entire comparison space under the band Weyls. Indeed the
closed generated span reduces all bounded multipliers of \(q\) since the low projection is decomposable
and the Weyls commute with them. In each fiber the Weyls are irreducible, as is seen by taking a
countable dense family on exhausting bands and using ordinary Fock irreducibility after dropping scalar
phases.

Each fiber low projection is nonzero. To see this, displace the vacuum by the negative profile on a
growing band, leaving mean radiation energy \(\int_{\mathrm{outside}} r |f^x|^2\to0\), and use
\(E(q)<D_*\). Thus the generated projection is one. Smooth interior
tests already generate this space by density on each fixed band.
Equation~\eqref{eq:58} on these tests therefore identifies the image
of \(W^s\) with the soft Weyl span of \(\mathcal L^c\), taken with
closure. On this image Section~\ref{sec:5} gives strong continuity
on each band. On the comparison side the profile restricted to that
band is square integrable. Approximation within the same band extends
the intertwining to every soft band test.

\section{The core, the orthogonal free modes and the tail}\label{sec:12}

First extend \(W^s\) to the core radiation Fock factor. Every vector of its image is vacuum for every
measured bounded core band by~\eqref{eq:21} and commutation with soft Weyls. Define on a total set
\[
 W^c\big(z\otimes W_c(h)\Omega\big)=\pi(h)W^s z ,
 \tag{60}\label{eq:60}
\]
with \(h\) supported on a bounded core band. Every finite list lies
in a common bounded core band, where the vacuum Gram matrices coincide.
Thus the map extends isometrically onto \(\mathcal K^c\), intertwining
all band Weyls. By covariance it intertwines translations with the extra free core
translations. The profile on the core is zero by the choice of \(\zeta\), and the low energy
restriction on this comparison forces the core radiation vacuum. Thus \eqref{eq:3} still holds.
Equation~\eqref{eq:60} uses measured radiation on top of the channel, without a high-frequency
localization in the Gross state.

\subsection{Removal of the free spectator and the incoming map}

Return the output to the original enlarged representation by \(D(B)\). The comparison profile in all
colors is now exactly \(\mathcal I f(q)\). Under the laboratory factorization into the active space and
the orthogonal spectator \(\mathfrak b\), the enlarged Hamiltonian is
\(H_{\mathrm{ren}}\otimes1+1\otimes d\Gamma_{\mathfrak b}(r)\), and the comparison also has this free
spectator factor.

Every finite-time laboratory Weyl for a spectator test is constant after the free phases cancel. Hence
the returned isometry \(\widetilde W^c\) satisfies
\[
 (1\otimes W_{\mathfrak b}(h))\widetilde W^c
     =\widetilde W^c(1\otimes W_{\mathfrak b}(h)).
\]
Start with band tests. On the free spectator factor alone, ordinary
Fock continuity extends this identity to every one-particle test.
Those Weyls generate the full algebra of bounded operators on the spectator
Fock space. Its vacuum projection and matrix units therefore imply
\[
 \widetilde W^c=\Omega_+\otimes1_{\mathfrak b}.
 \tag{61}\label{eq:61}
\]
This defines \(\Omega_+\) explicitly by~\eqref{eq:54}, \eqref{eq:60}, \eqref{eq:61} and the finite
profile change. The low-energy equality follows by restricting both sides to the spectator vacuum.

In the laboratory representation an active test
\(h\in\mathfrak h_{\rm band}\) acts only in the first factor.
The enlarged low space lies in \(\mathcal L\otimes\mathcal F_{\mathfrak b}\)
and contains \(\mathcal L\otimes\Omega_{\mathfrak b}\). Its generated
space is therefore \(\mathcal K_+\otimes\mathcal F_{\mathfrak b}\).
This proves the active translation and field intertwinings
and~\eqref{eq:3}. Section~\ref{sec:5} gives the strong limits on
\(\mathcal K_+\) for all band tests.

Complex conjugation in total momentum coordinates leaves the Hamiltonians
real, sends \(W(h)\) to \(W(-\bar h)\) on the same band and reverses time.
Conjugating the map on source and target gives \(\Omega_-\).

\subsection{Corrected radiation and residual multiplicity}

The range identification is essential to the tail assertion. To see the distinction, take normalized
packets \(w_i\) in the disjoint shells \(2^{-i-1}<r<2^{-i}\), \(i\ge1\).
Suppose that an extra amplitude \(\sum_i i^{-1/2}w_i\) remains after correction on every finite union
of shells. Its coherent occupation numbers on these shells are independent Poisson variables of means
\(1/i\).
The logarithm of the energy exponential moment at \(t>0\) is bounded by
\[
 \sum_{i\ge1}\frac{1}{i}\int |w_i(k)|^2(e^{tr}-1)\,d^3k
 \le t e^t\sum_{i\ge1}\frac{2^{-i}}{i}<\infty .
\]
Although the amplitude on each shell tends to zero, the vacuum probability on shells \(j+1,\ldots,l\)
is \(\exp(-\sum_{i=j+1}^l 1/i)\), which tends to zero for every fixed \(j\).
This example concerns local coherent laws and makes no assertion about the dynamics of~\eqref{eq:1}.
Likewise, a direct sum of two identical channels preserves a tail identity while doubling the vacuum
multiplicity. We therefore derive both conclusions from the unitary just constructed.

Apply \eqref{eq:21} for the active measured bands. Under the constructed unitary their energy and
momentum are the corresponding conjugated band generators in~\eqref{eq:2}. Exhaustion therefore leaves
precisely \((E(q),q)\). This identifies the residual \(q\) intrinsically, before correcting the Weyls
by \(e^{-2i\operatorname{Re}\langle h,f(q)\rangle}\). In the comparison the corrected Weyls are the
ordinary ones. For \(A_j=\{2^{-j}<r<2^j\}\) let \(Z(B')\) denote their vacuum projection on a band
\(B'\). Then
\[
 \begin{gathered}
 \lim_{j\to\infty}\sup_{l>j}
   \|(1-Z(A_l\setminus A_j))\psi\|=0\qquad(\psi\in\mathcal K_\pm),\\
 F=\operatorname*{s-lim}_{j\to\infty}\operatorname*{s-lim}_{l\to\infty}
                 Z(A_l\setminus A_j)=1 .
 \end{gathered}
 \tag{62}\label{eq:62}
\]
For fixed \(j\), the projections decrease as \(l\) increases, so the inner strong limit exists.
Finite-particle comparison packets supported in a single band are dense, and every sufficiently
late tail projection fixes such a packet. Since the projections are contractions, approximation gives the stated limit uniformly over \(l>j\) for each fixed vector.

On the full Weyl-generated space \(\mathcal K_\pm\), the simultaneous corrected vacuum
corresponds under \(\Omega_\pm\) exactly to \(L^2(\mathcal O,d^3q)\otimes\Omega\).
This statement is made before compressing the fields to any energy window, since a
Weyl operator need not preserve that window.
Multiplication by \(q\) on this space has Lebesgue spectral class and multiplicity one. The supremum in~\eqref{eq:62} cannot be extended to all unit vectors, even on Fock space.

The translation intertwining is for the full joint group. Consequently it also gives the fiberwise
statement almost everywhere upon disintegration by \emph{total} momentum on both sides. In particular
the comparison total momentum is \(q+P_{\mathrm{rad}}\), where \(P_{\mathrm{rad}}\) is the limit of the
conjugated band momenta. Disintegration by this sum does not identify a fixed residual \(q\) with a
fixed physical total momentum.

For clarity, the choices can be made in this order. Fix the finite coupling, the Gross splitting
point and the bounds in~\eqref{eq:5}, \eqref{eq:8b}. Choose the starting scale after fixing the scale-independent
initial contour and Hessian constants, then choose the ball and cutoff in Section~\ref{sec:3}.
Shrink the width in~\eqref{eq:12a} as in Section~\ref{sec:5}. All further summability requirements concern how late
to start the comparison for those fixed choices. The resulting interval is nonempty since
\(E(0)=E_*\) and \eqref{eq:8b} gives a whole ball of momenta with energy below the endpoint.
At \(\lambda=0\) the displacements vanish, \(E(P)=|P|^2/2\) near
zero and \(m_{\rm eff}=1\). The channel is free. At nonzero coupling
the vacuum identified above belongs to the corrected radiation fields
over residual momentum \(q\). In a physical Fock fiber at fixed total
momentum \(P\), the bottom is not an eigenvalue. See Dam and
Hinrichs~\cite[Theorem~2.7 and the massless specialization]{Dam-Hinrichs}
for the precise absence result. A change of momentum units normalizes
the kinetic coefficient, and the finite scalar shift in~\eqref{eq:1}
preserves the absence of a ground vector.
This completes the argument for both signs.\qed

\appendix
\section{Obstructions to extending the weak-coupling argument}\label{sec:obstructions}

At weak coupling one can use the smallness of the interaction both
to start the spectral construction and to bound the unmeasured energy.
For fixed, possibly large \(\lambda\), Section~\ref{sec:2} first moves
the ultraviolet splitting point while keeping the subtraction at 2.
Section~\ref{sec:3} separates the construction of the starting projection
in~\eqref{eq:10a}--\eqref{eq:10c} from the proof of the new real gap
and the centered derivative estimates in~\eqref{eq:10h}--\eqref{eq:10k}.
The displaced estimate in~\eqref{eq:25a}--\eqref{eq:26d} then excludes
positive residual energy. The small parameter in this last argument
is the width \(d(\lambda)\) of the open spectral interval. These
inequalities give no positive lower bound on the width uniform in
the coupling.

\subsection{Why the displacement norm alone is insufficient}

Truncated radial sums for the displacement norm do not control the kinetic cross term.
Differentiating a trial relativistic energy with an assigned mass cannot supply the velocity
bound for the interacting fibers either. Even the free moving Nelson bottom at small total momentum is
\(|P|^2/2\), obtained by minimizing \(|P-p|^2/2+|p|\) for \(|P|<1\).

The exact positive counterterm with the convention of~\eqref{eq:1} is
\[
 \lambda^2 E_{\mathrm{UV}}(\Lambda)=4\pi\lambda^2\log((\Lambda+2)/4).
\]
Changing the lower end of the Gross displacement to \(\kappa\) leaves the finite constant
\(4\pi\lambda^2\log((\kappa+2)/4)\). Dropping that constant would change the energy origin
as \(\kappa\) changes. The two terms \(r^2 B/2\) and \(r^2|B|^2/2\) in the cancellation
come from different operations, commuting a momentum through a field and contracting a pair.

A bound on the displacement alone cannot prove form convergence.

\begin{center}
\small
\renewcommand{\arraystretch}{1.15}
\setlength{\tabcolsep}{5pt}
\begin{tabularx}{\linewidth}{@{}llY@{}}
\toprule
\textbf{Quantity above \(\kappa\)} & \textbf{Size or bound} & \textbf{Role} \\
\midrule
\(\|B\|^2\) & \(\le4\pi\lambda^2/\kappa^2\) & Existence of the ordinary Gross unitary \\
\addlinespace[2pt]
\(\|kB/\sqrt r\|^2\) & \(8\pi\lambda^2/(\kappa+2)\) & Annihilation in the kinetic cross term \\
\addlinespace[2pt]
\(\int |kB|^2/\sqrt r\) & \(\le16\pi\lambda^2/\sqrt\kappa\) & Two-annihilator estimate with the hard sector count \\
\addlinespace[2pt]
\(\|kB\|^2\) & Infinite for nonzero coupling & A separate bare creation bound fails \\
\bottomrule
\end{tabularx}
\end{center}

For example, the second line grows linearly in \(|\lambda|\) if
\(\kappa=10|\lambda|\) and \(|\lambda|\) tends to infinity. The displacement norm remains
bounded in that regime. In \eqref{eq:4}--\eqref{eq:5}, \(\kappa=2^{14}(1+\lambda^2)\) controls the cross,
number and pair forms together. The free form domain is common in Gross coordinates.
Transporting it back by \(D(B)\) matters. In particular \(D(B)\Omega\) has infinite free kinetic
second moment for nonzero charge.

\subsection{A simple ground projection without closeness to the bare vacuum}

A form bound with a large additive constant gives no useful simple ground projection on a
small energy interval. We use three properties of the restricted systems.

\begin{enumerate}
\item At finite UV cutoff the scalar potential is real Gaussian multiplication. Taking modulus at
   zero momentum and multiplying phases by positive integers gives~\eqref{eq:8a}. The high-momentum bound
   from~\eqref{eq:5} turns phase scaling into the quantitative lower bound \eqref{eq:8b}. This separates the
   low sublevel from all large momenta. A global minimum alone would not imply local convexity.
\item At zero momentum \(a(k)\xi\) can have a nonintegrable leading term in its squared norm.
   In \eqref{eq:10b} the added amplitude \(m_j\zeta g/r\) cancels the scalar source. This argument keeps
   \(T_k D\xi\) on spectral packets. Replacing \(D\xi\) by zero would assume the very eigenvector
   the argument must produce. The remaining mark is bounded by \(C/r\), whose square is integrable
   near zero in three dimensions. At the upper end it is the Gross-transformed vector whose
   field energy controls the tail. Compactness uses annular derivatives between these ends,
   with separate annuli on either side of the Gross splitting sphere.
\item The limiting form for this compactness argument uses an infrared displacement only via
   its weighted kernels. There is no limiting displacement unitary in Fock space when
   \(\lambda\ne0\). Positivity and the Gaussian indicator argument establish simplicity for
   that auxiliary form. Simplicity and compactness exclude two orthogonal vectors within
   \(b/8\) of the restricted bottom. New free modes below \(b\) used to compare different
   Hilbert spaces must be kept in vacuum when counting the rank.
\end{enumerate}

The iteration adds a whole color without requiring its coupling divided by its frequency to be
small. The coherent ground overlap on one shell may be extremely small in the original coordinates.
The displaced oscillator has the same gap as the free oscillator. The estimate \eqref{eq:10i} uses its
vacuum projection and the old projection at \emph{fixed} \(Q\) after controlling the cost of replacing
\(Q-K\) on low states. This use of the fixed projection allows a rank-one product.

\subsubsection{Control of the second derivative}

An energy error \(O(b)\) on an analytic disk of radius comparable to \(\sqrt b\) gives a Hessian
error of order one per step. Those errors need not sum. The proof first keeps
\(H_j(Q-K)+S\) together as a direct integral. On the relevant spectral subspace
\(\|S\xi\|\le C b\). Beyond the Taylor region \(S>\alpha\sqrt b\), use the global drop bound
and pay \(C S^2/\sqrt b\) in an expectation. This gives \(O(b^{3/2})\) after integration.

The new centered contour in~\eqref{eq:10j} needs only the old Hessian, the coarse energy comparison and
the already proved real gap. It yields a third derivative of order \(b^{-1/2}\). Taking the real
difference step \(u=b^{2/3}\) bounds the Hessian increment by
\[
 C\big(b^{3/2}/u^2+b/u+u b^{-1/2}\big)=O(b^{1/6}).
\]
The radii lost in this argument sum to less than the available initial radius. The starting scale
can be taken small after the constants are fixed. On the resulting fixed interior ball the error in
\eqref{eq:12} improves to \(O(b^2)\). The Hessian lower bound at zero uses \eqref{eq:8b} only after \(C^2\) convergence.

\subsection{The subtraction in the radiation estimate}

For the physical low vector, \eqref{eq:24} leaves an error \(C_0\lambda^2 b\). A hypothetical residual
excess \(a\) is tested with \(b\) a large fixed multiple of \(a\). Shrinking the spectral window
in this inequality does not make \(\lambda^2 b/a\) small.

The change in~\eqref{eq:25b} is to use \(a(k)+g_i(k)/r\) in three-dimensional measure. Its source after
pull-through is
\[
 (g_i/r)\big(k\cdot V(P)-r^2/2\big).
\]
The reversed displacement sign leaves the scalar forcing \(2g_i\). Bounding \(V\) on an input
alone would also be invalid in the UV limit. Instead, at energies relative to \(E_*\) at most
\(d\) on the input and \(\delta=\sqrt d\) on the marked output, the \emph{two-sided form}
bound costs \(C\sqrt\delta\). A heat integral across the gap \(\delta-d\) bounds the high
part of the displaced mark by \(Cs/\delta\) for a band of scale \(s\).

The radial propagation estimate always uses a fixed-width energy cutoff. On a time interval of
length \(M/s\), with \(M=d^{-1/8}\), \eqref{eq:25d} uses the narrow projections only for a norm estimate.
The remaining integral begins at elapsed time \(M/s\) and uses the original scalar source.
For \(s\le d^{3/4}\) the three errors are bounded by
\[
 C\left(M\sqrt\delta+s/\delta+M^{-1}\right)\le C' d^{1/8}.
\]
Using the narrow cutoff inside the radial derivative estimate would introduce uncontrolled
cutoff-dependent constants. Taking time to infinity first on a fixed band, then summing with the
majorant of~\eqref{eq:23}, avoids any interchange requiring a uniform initial radial moment.

For the projection test, take a nonzero partial inner product in finitely many measured
bands, preserve the residual observables and put those bands in vacuum. This produces \eqref{eq:26}
with measured energy at most \(a/1024\). Set \(M_0'=2^{16}\) and
\(M_0'a\le b<2M_0'a\). The following margins are uniform for \(0<a\le d\).

\begin{center}
\small
\renewcommand{\arraystretch}{1.15}
\setlength{\tabcolsep}{5pt}
\begin{tabularx}{\linewidth}{@{}Yl@{}}
\toprule
\textbf{Term} & \textbf{Control} \\
\midrule
Leading loss of old projection in norm & \(\sqrt{2/(c_g M_0')}=1/16\) \\
\addlinespace[2pt]
Leading measured contribution in~\eqref{eq:26d} divided by \(\sqrt a\) & \(\sqrt{5/4096}<1/4\) \\
\addlinespace[2pt]
Errors in~\eqref{eq:26d} divided by \(\sqrt a\) & \(C(\sqrt{2M_0'}d^{1/8}+2M_0'\sqrt d)\) \\
\addlinespace[2pt]
Recoil commutator divided by \(a\) & \(C(2M_0')^{3/2}\sqrt d\) \\
\addlinespace[2pt]
Taylor remainder divided by \(a\) & \(C(2M_0')^2 d\) \\
\bottomrule
\end{tabularx}
\end{center}

The condition \(2M_0'd\le d^{3/4}\) and all the small error conditions hold for some positive
\(d\) at every fixed coupling. Once the errors are absorbed, \eqref{eq:26b} is at least \(5a/8\)
and \eqref{eq:26c} is at most \(3a/16\). The contradiction establishes \eqref{eq:27}.
Subtraction at rest suffices for~\eqref{eq:25a}. For nonzero coupling
and two distinct fixed subluminal velocities the squared norm of the
profile difference on \((\delta,b)\) grows as a positive multiple of
\(\log(b/\delta)\), as computed in Section~\ref{sec:1}. The wave
operators consequently use the velocity \(\nabla E(q)\).

\subsection{Recoil, propagation and range}

The scalar analogue of the derivative correction is
\(\sum_l(\partial_l\varphi_j)(w)(Q-w)_l\).
Equation~\eqref{eq:44} and the differentiated form equation show the cancellation. Evaluating the hard
vector at the full residual momentum retains this term and every higher order. Taylor expansion
is confined to the differences created by changing a slot. The hard field stays in the same
factor because \(u_c=1\) for \(r\ge1.9\). The kinetic differences still see the soft momentum.
The double difference \eqref{eq:50} transfers one unbounded kinetic factor to the form test and leaves
only a core annihilator against a core form weight. The integrated error is \(O(b^{3/40})\)
in the form dual and \(O(b^{3/80})\) in norm by interpolation. Both series converge.

The order of the limits is essential.

\begin{enumerate}
\item At a fixed finite set of colors, the extracted first and second marks identify the measured
   translations in~\eqref{eq:29}. The second mark accounts for distinct slots in the squared norm.
   Only then is the set increased to obtain \eqref{eq:28}.
\item Apply \eqref{eq:12} on the near vector with both copies of the tail momentum in the old ground projection.
   Undo the extra split at fixed indices and take the near excess threshold to zero. The preparation
   time at each index can be arbitrarily large.
\item Use \eqref{eq:32}--\eqref{eq:33} uniformly in that time. In \eqref{eq:38} the conversion between a rotation at fixed total
   momentum and a displacement at fixed residual momentum need only converge on each individual
   packet. Equation~\eqref{eq:56} is obtained by summing the substituted dynamics before taking that limit.
\item Translation intertwining makes distance to the closed range independent of the preparation
   time. The low projection and isometry then turn closure into equality of ranges. After adjusting
   the step profile, all free spectator Weyls intertwine. Their matrix units remove the extra
   copies, including on entangled vectors.
\end{enumerate}

\subsection{Why the tail and multiplicity require surjectivity}

The two examples in Section~\ref{sec:12} separate three assertions.
The harmonic sequence of shell occupations has finite energy yet
zero probability of a vacant infinite tail. Doubling the channel
preserves the tail identity and changes the vacuum multiplicity.
Surjectivity identifies the representation in which both conclusions
hold. The distinction between this vacuum and a physical fiber ground
state is explained at the end of Section~\ref{sec:12}.

For Rayleigh scattering below ionization, Griesemer and
Ku{\ss}maul~\cite[Theorem~1.1, condition~(3)]{Griesemer-Kussmaul}
give a criterion for an individual state in a spectral interval
\([E,\lambda')\) starting at the ground energy. Under their regularity
assumption \(\mu>1/2\), for sufficiently small positive coupling and
in the absence of eigenvalues in \((E,\lambda')\), the state scatters
if and only if \(\|1_{N\ge m}e^{-itH_{\rm nel}}\psi\|\to0\) as
\(m,t\to\infty\) jointly. Their index \(\mu\) is unrelated to our
momentum radius. This condition concerns the tail of the number
distribution. Here~\eqref{eq:25a} controls the soft radiation by an
energy weight after displacement, without assuming a finite mean
total number.

\subsection{Scope of the finite checks}

The accompanying program \texttt{verify.py} checks polynomial identities
for finitely many modes, including the recoil and displacement signs,
and finite matrix identities for recombination and spectator removal.
It uses rational arithmetic for the ultraviolet majorant, the phase
algebra, the scale exponents and selected gap and residual-energy
margins. Numerical quadrature tests the radial and angular integrals
at sample parameters. Finite Weyl products test the translation phase.
Occupation examples illustrate the distinction between energy and
number, and finite Poisson products illustrate the tail obstruction.
The domain and compactness arguments, the moving spectral gap,
propagation, the strong limits, surjectivity and the conclusions on
the tail and multiplicity are proved analytically.

\section*{Acknowledgments and author contributions}
\addcontentsline{toc}{section}{Acknowledgments and author contributions}
Sections~\ref{sec:1}--\ref{sec:2} and~\ref{sec:4}--\ref{sec:12}
adapt text, notation and the comparison construction from our
weak-coupling analysis (\copyright\ 2027 Qian Peng and Peiwei Wu,
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}).

Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}